\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=29mm,right=29mm,top=30mm,bottom=30mm]{geometry}
\usepackage{amssymb,microtype,booktabs,array,xcolor,graphicx}
\usepackage{hyperref}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{refred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{colorlinks=true,citecolor=citeblue,linkcolor=refred,urlcolor=urlgreen,
 bookmarksnumbered=true,pdfdisplaydoctitle=true,
 pdftitle={Seven series for 1/pi of types IX and X},
 pdfauthor={Vedran Mendusic and Santiago Pineda Montoya}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\jj}{\mathrm{j}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\CT}{\operatorname{CT}}
\newcommand{\I}{\mathcal I}
\newcommand{\SX}{\mathcal X}
\newcommand{\SI}{\mathcal S}
\newcommand{\bc}[1]{\binom{2#1}{#1}}
\newcommand{\conj}[1]{\overline{#1}}
\allowdisplaybreaks[1]
\title[Seven series for $1/\pi$ of types IX and X]{Seven series for $1/\pi$ of types IX and X}
\author{Vedran Men\dj{}u\v{s}i\'c}
\address[V.~Men\dj{}u\v{s}i\'c]{Independent researcher, Croatia}
\author{Santiago Pineda Montoya}
\address[S.~Pineda Montoya]{Independent researcher, Medell\'in, Colombia}
\email[S.~Pineda Montoya]{sapinedamoscience@gmail.com}
\date{25 December 2026}
\begin{document}
\begin{abstract}
Seven series for $1/\pi$ conjectured by Z.-W.~Sun are proved. Their summands contain a central binomial coefficient and two generalized central trinomial coefficients $T_n(b,c)=[z^n](z^2+bz+c)^n$: the three series of type~X, with $\binom{2n}{n}T_n(b,c)T_{2n}(d,l)$, the two series of type~IX, with $\binom{2n}{n}T_n(b,c)T_n(d,l)$, and the two companions of the latter in which the linear weight is replaced by a polynomial of degree five. Each sum is the integral of a two-form over a torus on a double cover $W^2=P$ of the plane. A polynomial identity decomposes the two-form into an exact form and finitely many forms $\dd\bigl((h/W)\,\dd C/C\bigr)$ attached to curves $C=0$ along which $P$ is a constant multiple $\kappa h^2$ of a square, and a lemma based on Stokes' theorem shows that each of these contributes an integral multiple of $4\pi\ii/\sqrt{\kappa}$, whether or not the torus meets the curve transversally. The integers are then determined by a symmetry of the torus and by rational enclosures of partial sums; in one case three of them survive, and they are separated by a B\'ezout bound for winding numbers together with a norm in $\Q(\sqrt2,\sqrt5)$. The two series with quintic weights involve the same integers. All polynomial identities are reproduced by a program in exact arithmetic.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction and main results}\label{s:intro}
For complex numbers $b$ and $c$ the generalized central trinomial coefficient is the coefficient of $z^n$ in $(z^2+bz+c)^n$,
\begin{equation}\label{eq:T}
T_n(b,c)=[z^n](z^2+bz+c)^n=\sum_{i=0}^{\lfloor n/2\rfloor}\binom n{2i}\binom{2i}{i}\,b^{n-2i}c^{i}.
\end{equation}
Since 2011 Z.-W.~Sun has formulated ten types of conjectural series for $1/\pi$ whose summands contain these numbers \cite{Sun14,Sun20,Sun23,Sun26}. In the two most recent types a central binomial coefficient is multiplied by two trinomial coefficients with different parameters,
\begin{equation}\label{eq:types}
\begin{aligned}
\text{type IX:}\quad&\sum_{n=0}^{\infty}\frac{v_0+v_1n}{m^n}\bc{n}T_n(b,c)\,T_n(d,l),\\
\text{type X:}\quad&\sum_{n=0}^{\infty}\frac{v_0+v_1n}{m^n}\bc{n}T_n(b,c)\,T_{2n}(d,l).
\end{aligned}
\end{equation}
Sun found two series of type~IX in 2020 \cite[Conjecture~4.1]{Sun23} and three of type~X in March 2026 \cite[Conjecture~2.1]{Sun26}. In \cite[Conjecture~7.9]{Sun21} he attached to each of the two series of type~IX a companion in which the linear weight $v_0+v_1n$ is replaced by $n^3$ times a quadratic polynomial. All seven identities are proved below. Throughout, radicals of positive numbers denote positive square roots.

\begin{mainthm}[Type X]\label{thm:A}
The following identities hold:
\begin{align}
\sum_{n=0}^{\infty}\frac{24n+5}{76^{2n}}\bc{n}T_n(1,-12)\,T_{2n}(8,-3)&=\frac{\sqrt{38\,(120+73\sqrt3)}}{6\pi},\tag{X1}\label{eq:X1}\\
\sum_{n=0}^{\infty}\frac{585n+136}{(-85^2)^{n}}\bc{n}T_n(8,-9)\,T_{2n}(7,-9)&=\frac{85\sqrt{255}}{6\pi},\tag{X2}\label{eq:X2}\\
\sum_{n=0}^{\infty}\frac{16n+3}{(-202^2)^{n}}\bc{n}T_n(19,-20)\,T_{2n}(9,-5)&=\frac{43\sqrt{101}}{75\pi}.\tag{X3}\label{eq:X3}
\end{align}
\end{mainthm}

\begin{mainthm}[Type IX]\label{thm:B}
The following identities hold:
\begin{align}
\sum_{n=0}^{\infty}\frac{4290n+367}{3136^{n}}\bc{n}T_n(14,1)\,T_{n}(17,16)&=\frac{5390}{\pi},\tag{IX1}\label{eq:IX1}\\
\sum_{n=0}^{\infty}\frac{540n+137}{3136^{n}}\bc{n}T_n(2,81)\,T_{n}(14,81)&=\frac{98\,(10+7\sqrt5)}{3\pi}.\tag{IX2}\label{eq:IX2}
\end{align}
\end{mainthm}

\begin{mainthm}[Quintic weights]\label{thm:C}
Put
\begin{align*}
P_1(n)={}&8566416619450156417918110n^{2}-73211973506397665606012003n\\
&+109289868688706912564582106,\\
P_2(n)={}&650373941133830880n^{2}-11795256486234065124n\\
&+5657835264086004473.
\end{align*}
Then
\begin{align}
\sum_{n=1}^{\infty}\frac{n^3P_1(n)}{3136^{n}}\bc{n}T_n(14,1)\,T_{n}(17,16)&=-\frac{70662375766828100018060759}{24\,\pi},\tag{IX1S}\label{eq:IX1S}\\
\sum_{n=1}^{\infty}\frac{n^3P_2(n)}{3136^{n}}\bc{n}T_n(2,81)\,T_{n}(14,81)&=-\frac{49}{2916\,\pi}\,\bigl(16031198128567258016\notag\\
&\hphantom{{}=-\frac{49}{2916\,\pi}\,\bigl(}+6632521068118111355\sqrt5\,\bigr).\tag{IX2S}\label{eq:IX2S}
\end{align}
\end{mainthm}

Theorem~\ref{thm:A} is \cite[Conjecture~2.1]{Sun26}, Theorem~\ref{thm:B} is \cite[Conjecture~4.1]{Sun23}, and Theorem~\ref{thm:C} is \cite[Conjecture~7.9]{Sun21}; the labels of the seven identities are Sun's. The series converge geometrically: the $n$-th term is bounded in absolute value by $|V(n)|\rho^n$, where $V$ is the polynomial weight and $\rho$ equals $\frac7{19}$, $\frac8{17}$, $\frac{21}{101}$ for \eqref{eq:X1}, \eqref{eq:X2}, \eqref{eq:X3}, $\frac{25}{49}$ for \eqref{eq:IX1}, \eqref{eq:IX1S} and $\frac{40}{49}$ for \eqref{eq:IX2}, \eqref{eq:IX2S} (Lemmas~\ref{lem:modelX} and~\ref{lem:modelIX}).

The proofs yield slightly more than the seven evaluations. For each of the five parameter sets they determine the periods of finitely many explicit differential forms on a torus (Propositions~\ref{prop:periodsX} and~\ref{prop:periodsIX}), and every polynomial weight for which a certificate of the kind described below exists is then evaluated by the same periods (Corollary~\ref{cor:weights}). The quintic weights of Theorem~\ref{thm:C} are instances of this principle.

\subsection{Earlier work}\label{ss:earlier}
The paragraphs of this subsection record the sources of the conjectures and the results on them known to the authors.

\emph{The conjectures.} The identities \eqref{eq:IX1} and \eqref{eq:IX2} are stated in \cite{Sun23}, a preprint of September 2020 published in 2023, together with congruences that motivated them. The identities \eqref{eq:IX1S} and \eqref{eq:IX2S} appear in \cite[Section~7]{Sun21} among many companions ``of type S'' of earlier series; they are instances of the general expectation \cite[Conjecture~1.1]{Sun21} that a series for $1/\pi$ with a linear weight has, for every non-constant polynomial $P$, a companion with a weight $P(n)\,Q(n)$, $\deg Q\le 2$. According to \cite[Remark~2.1]{Sun26}, \eqref{eq:X1} and \eqref{eq:X2} were found on 18 March 2026 and \eqref{eq:X3} on 20 March 2026.

\emph{Series of the earlier types.} Many of Sun's series of types I--V were proved by modular parametrisations of generating functions of Legendre polynomials, starting with the work of Chan, Wan and Zudilin \cite{CWZ13} and of Wan and Zudilin \cite{WZ12}. The summands of types IX and X contain two trinomial factors with unrelated parameters, and no generating function of that kind is used below.

\emph{Recent notes on the seven series.} Several unrefereed notes on these series became public in December 2026, most of them produced with the help of AI systems; the following list is what a search on 24 December 2026 returned.
\begin{itemize}
\item[(a)] For \eqref{eq:IX1}, Hughes \cite{Hug26} gives a proof by elliptic integrals, accompanied by a formalisation in Lean~4. Another formal proof of \eqref{eq:IX1} in Lean~4 had been submitted two days earlier to the repository \cite{OMA}. Both sources treat \eqref{eq:IX1} only.
\item[(b)] For \eqref{eq:X1}--\eqref{eq:X3}, the repository \cite{Shr26} contains a computer-assisted argument that reduces the three series to modular evaluations at levels $10$ and $6$; its description states that no earlier proof was known to its author on 8 December 2026.
\item[(c)] The repository \cite{Atlas} contains notes, written in Chinese and without the name of an author, that derive \eqref{eq:X1}--\eqref{eq:X3} and, in a later note, \eqref{eq:IX1} and \eqref{eq:IX2} from ``completing-the-square'' identities for a square-root kernel integrated over a rectangle, the value of the sum being collected from the corners of the rectangle.
\end{itemize}
The sources (a) and (b) do not contain \eqref{eq:IX1S} or \eqref{eq:IX2S}. The notes of \cite{Atlas} were added to the repository between 20 and 23 December 2026. One of them, \texttt{sun\_primed\_S\_zh.md}, states the evaluations of the series of \cite[Section~7]{Sun21}, among them these two companions, and describes their derivation: the weight of degree five is expanded on the curves of the linear series, and the constants of the curves are obtained by linear elimination. This is the mechanism of Corollary~\ref{cor:weights}; the certificates of Sections~\ref{s:X} and~\ref{s:IX} and of the appendix were computed by the authors and were not taken from \cite{Atlas}. The notes in (c) and the certificates of Sections~\ref{s:X} and~\ref{s:IX} share one idea: both use curves along which the polynomial under a square root becomes a constant multiple of a square. The proofs given here are self-contained and do not rely on any of the sources (a)--(c). They differ from (c) in the way the contribution of such a curve is evaluated: the integral is taken over a closed torus, and a topological lemma (Lemma~\ref{lem:winding}) identifies the contribution of each curve as an integer multiple of an explicit algebraic number without any analysis of the points where the torus meets the curve. The integers are found from symmetry and from rational bounds, and the same integers serve for the linear and for the quintic weights.

\subsection{Method of proof}\label{ss:method}
The structure of the argument is the same for all seven series; Figure~\ref{fig:dep} shows the dependencies between the statements.

\emph{Step 1: a period.} Write $x=b+\sqrt c\,(t+t^{-1})$ and $z=d+\sqrt l\,(s+s^{-1})$. Then $T_n(b,c)$ is the constant term of $x^n$ and $T_n(d,l)$ that of $z^n$, and $\sum_n\binom{2n}{n}n^j(q/4)^n=R_j(q)/\sqrt{1-q}$ with a rational function $R_j$. Hence a series \eqref{eq:types} with a polynomial weight $V$ is, up to a constant, the integral of $R_V(q)\,\Omega$ over a torus $\Gamma=\{|t|=|s|=R\}$, where $q$ is a monomial in $x,z$, the form $\Omega=\dd u\wedge\dd y/W$ is written in suitable coordinates $(u,y)$, and $W$ is a square root of a polynomial $P(u,y)$ (Lemmas~\ref{lem:modelX} and~\ref{lem:modelIX}).

\emph{Step 2: a certificate.} A \emph{splitting curve} is a triple $\sigma=(C,h,\kappa)$ of two polynomials and a nonzero constant such that $C$ divides $P-\kappa h^2$. It defines the form $\beta_\sigma=(h/W)\,\dd C/C$, which is singular where $C=0$, but whose differential is a smooth multiple of $\Omega$. For each series there are explicit splitting curves $\sigma_j$, constants $c_j$ and polynomials $A,B$ such that
\[
R_V\,\Omega=-D\,\dd\eta-D\sum_j c_j\,\dd\beta_{\sigma_j},\qquad \eta=\frac{A\,\dd u+B\,\dd y}{g^{\ell}\,W},
\]
which is an identity between polynomials (Propositions~\ref{prop:certX} and~\ref{prop:certIX}). The exact form $\dd\eta$ has integral zero.

\emph{Step 3: integrality.} Lemma~\ref{lem:winding} shows that $\int_\Gamma\dd\beta_\sigma$ is an integral multiple of $4\pi\ii/\sqrt{\kappa}$; the integer is a winding number of $C$ along a system of curves on $\Gamma$. The series is therefore a combination of the numbers $c_j/\sqrt{\kappa_j}$ with integer coefficients, divided by $\pi$.

\emph{Step 4: the integers.} A complex conjugation on the torus shows that some of the integers vanish and relates the others in pairs (Lemmas~\ref{lem:symX} and~\ref{lem:symIX}). In six of the seven cases one integer remains, and a crude rational enclosure of a partial sum decides it. For \eqref{eq:IX2} three integers $n_1,n_2,n_3$ remain and $\frac{3\pi}{98}$ times the sum equals $2\sqrt2\,n_1+7\sqrt5\,n_2-10\,n_3$. Here Lemma~\ref{lem:degree} bounds $|n_j|$ by $64$ through B\'ezout's theorem, a norm from $\Q(\sqrt2,\sqrt5)$ gives a lower bound for nonzero linear forms of this size, and an enclosure of the sum with $221$ terms falls below that bound.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{figures/dependencies.pdf}
\caption{Dependencies between the statements. Thick frames mark the main theorems; dashed frames mark the computations carried out in exact rational arithmetic.}\label{fig:dep}
\end{figure}

\subsection{Organisation and conventions}\label{ss:conv}
Section~\ref{s:winding} contains the two topological lemmas, which concern smooth functions on a closed surface and Laurent polynomials on a torus. Section~\ref{s:forms} develops the calculus of the forms $\beta_\sigma$ and $\eta$ and ends with the period formula (Proposition~\ref{prop:period}). Sections~\ref{s:X} and~\ref{s:IX} treat the types X and IX. Section~\ref{s:remarks} collects remarks, Section~\ref{s:code} describes the accompanying program, and the appendix lists the two pairs of polynomials needed for the quintic weights.

The letter $\ii$ denotes the imaginary unit and $\jj$ a square root of a negative integer $l$ specified in each case. Tori $\{|t|=|s|=R\}$ are oriented by $\dd\arg t\wedge\dd\arg s$. For a Laurent polynomial $F$ in $t,s$, the constant term is denoted by $\CT F$; thus
\begin{equation}\label{eq:CT}
\int_{|t|=|s|=R}F\;\frac{\dd t}{t}\wedge\frac{\dd s}{s}=(2\pi\ii)^2\,\CT F=-4\pi^2\,\CT F .
\end{equation}
The principal branch of the square root is used for $\sqrt{1-q}$ when $|q|<1$. An identity between polynomials or rational functions with rational coefficients (or coefficients in a quadratic field) is said to be \emph{verified by the program} when it is one of the assertions tested in exact arithmetic by the program of Section~\ref{s:code}; every such identity can also be checked by expanding both sides.

\section{Two lemmas on closed surfaces}\label{s:winding}
The topological input of the proofs consists of two statements. The first concerns smooth complex functions on a closed surface and uses no complex structure; it is the reason why the integrals of Section~\ref{s:forms} are integer multiples of algebraic numbers. The second bounds the integers in the situation of a torus and a Laurent polynomial.

\subsection{The period lemma}\label{ss:winding}
A \emph{closed surface} is a compact smooth manifold of dimension two without boundary. The following lemma is applied later with $\Gamma$ a torus, $f=h/W$ and $C$ the restriction of a polynomial.

\begin{lemma}[Period lemma]\label{lem:winding}
Let $\Gamma$ be a closed oriented surface, let $r\in\C$, $r\ne0$, and let $C,f,L\colon\Gamma\to\C$ be smooth functions such that
\begin{equation}\label{eq:fCL}
f^2-r^2=C\,L
\end{equation}
and such that the set $\{C\ne0\}$ is dense in $\Gamma$. On this set put $\beta=f\,\dd C/C$. Then:
\begin{itemize}
\item[(i)] the two-form $\dd\beta$ on $\{C\ne0\}$ extends to a smooth two-form on $\Gamma$, again denoted by $\dd\beta$;
\item[(ii)] for every regular value $\delta\in(0,4|r|^2)$ of the function $|f-r|^2$, the set $U=\{|f-r|^2\le\delta\}$ is a compact surface with boundary, $C$ has no zero on $\partial U$, and
\begin{equation}\label{eq:Ibeta}
\I(\beta):=-\frac1{4\pi\ii}\int_\Gamma\dd\beta=\frac{r}{2\pi\ii}\int_{\partial U}\frac{\dd C}{C},
\end{equation}
where $\partial U$ carries the boundary orientation;
\item[(iii)] consequently $\I(\beta)\in r\,\Z$.
\end{itemize}
\end{lemma}

\begin{proof}
By \eqref{eq:fCL}, $f=\pm r$ at every zero of $C$. The sets
\[
Z_+=\{C=0,\ f=r\},\qquad Z_-=\{C=0,\ f=-r\}
\]
are therefore closed, disjoint, and their union is $\{C=0\}$. Put $O_+=\Gamma\setminus Z_-$ and $O_-=\Gamma\setminus Z_+$; these are open sets covering $\Gamma$.

On $\{C\ne0\}$ define $\beta_+=(f-r)\,\dd C/C$ and $\beta_-=(f+r)\,\dd C/C$. We claim that $\beta_+$ extends to a smooth one-form on $O_+$. Let $p\in O_+$ with $C(p)=0$. Then $p\in Z_+$, so $f(p)+r=2r\ne0$ and $f+r$ has no zero in a neighbourhood $N$ of $p$. On $N\cap\{C\ne0\}$, \eqref{eq:fCL} gives $(f-r)/C=L/(f+r)$, hence
\[
\beta_+=\frac{L}{f+r}\,\dd C\qquad\text{on }N\cap\{C\ne0\}.
\]
The right-hand side is smooth on $N$, and $\{C\ne0\}$ is dense; this proves the claim. In the same way $\beta_-$ extends smoothly to $O_-$, with $\beta_-=L\,\dd C/(f-r)$ near the points of $Z_-$.

Since $\dd(\dd C/C)=0$ on $\{C\ne0\}$, we have $\dd\beta_+=\dd\beta=\dd\beta_-$ there. The smooth forms $\dd\beta_+$ on $O_+$ and $\dd\beta_-$ on $O_-$ agree on the dense subset $\{C\ne0\}$ of $O_+\cap O_-$, hence on $O_+\cap O_-$, and they define a smooth two-form on $\Gamma=O_+\cup O_-$ which extends $\dd\beta$. This is (i).

For (ii), let $\phi=|f-r|^2$, a smooth real function on $\Gamma$. By Sard's theorem \cite[\S2]{Mil65} almost every $\delta\in(0,4|r|^2)$ is a regular value of $\phi$. For such $\delta$ the sets $U=\{\phi\le\delta\}$ and $U'=\{\phi\ge\delta\}$ are compact surfaces with the common boundary $\{\phi=\delta\}$, a finite union of circles \cite[\S2, Lemma~3]{Mil65}, and the boundary orientations of $\partial U$ and $\partial U'$ are opposite. On $Z_+$ we have $\phi=0<\delta$ and on $Z_-$ we have $\phi=4|r|^2>\delta$. Hence $U\subset O_+$, $U'\subset O_-$, and $\partial U$ contains no zero of $C$. Stokes' theorem on $U$ and on $U'$ gives
\[
\int_\Gamma\dd\beta=\int_U\dd\beta_++\int_{U'}\dd\beta_-=\int_{\partial U}\beta_+-\int_{\partial U}\beta_-=-2r\int_{\partial U}\frac{\dd C}{C},
\]
because $\beta_+-\beta_-=-2r\,\dd C/C$ on $\partial U$. Multiplication by $-1/(4\pi\ii)$ gives \eqref{eq:Ibeta}. If $\partial U$ is empty, both sides vanish.

Finally, for every closed curve $\gamma$ on which $C$ has no zero, $\frac1{2\pi\ii}\int_\gamma\dd C/C$ is the winding number of $C\circ\gamma$ about the origin, an integer. This proves (iii).
\end{proof}

The integer $\I(\beta)/r$ is thus the total winding number of $C$ along $\partial U$. The proof makes no assumption on the zero set of $C$ beyond the factorisation \eqref{eq:fCL}: the zeros may be degenerate or fill curves.

\begin{remark}[Geometric meaning]\label{rem:meaning}
In the applications $f=h/W$, where $W^2=P$ on a torus $\Gamma$ and $P-\kappa h^2$ is divisible by $C$. On the surface $w^2=P(u,y)$ the equation $C=0$ then defines two curves, $w=\sqrt\kappa\,h$ and $w=-\sqrt\kappa\,h$, and the form $(h/w)\,\dd C/C$ has logarithmic poles along them with residues $1/\sqrt\kappa$ and $-1/\sqrt\kappa$. The sets $Z_\pm$ are the intersections of $\Gamma$ with the two curves, and when these intersections are transversal the integer $\I(\beta)\sqrt\kappa$ is the intersection number of $\Gamma$ with the first curve. Lemma~\ref{lem:winding} replaces the local analysis of the intersections by one application of Stokes' theorem. This is essential below, where nothing is assumed about the position of the torus relative to the curves.
\end{remark}

\subsection{A bound for the winding numbers}\label{ss:degree}
For the series \eqref{eq:IX2} three winding numbers have to be determined simultaneously, and an a priori bound is needed. The bound comes from counting common zeros of two plane curves.

\begin{lemma}[Degree bound]\label{lem:degree}
Let $\Gamma=\{(t,s)\in\C^2:\ |t|=|s|=R\}$ with $R>0$. In the situation of Lemma~\ref{lem:winding}, suppose that $C$ is the restriction to $\Gamma$ of a Laurent polynomial in $t,s$ all of whose monomials $t^is^j$ satisfy $|i|\le k$ and $|j|\le k'$. Then
\[
\bigl|\I(\beta)/r\bigr|\le(2k+2k')^2 .
\]
\end{lemma}

\begin{proof}
Let $U$ be as in Lemma~\ref{lem:winding}(ii) and $n=\frac1{2\pi\ii}\int_{\partial U}\dd C/C=\I(\beta)/r$. If $\partial U$ is empty then $n=0$. Otherwise $\mu=\min_{\partial U}|C|$ is positive. Regard $C|_\Gamma$ as a smooth map $\Gamma\to\R^2$. By Sard's theorem it has a regular value $\delta\in\C$ with $|\delta|<\mu$. For $0\le\theta\le1$ the function $C-\theta\delta$ has no zero on $\partial U$, so the winding number of $C-\theta\delta$ along $\partial U$ does not depend on $\theta$, and $n$ is the winding number of $F:=C-\delta$ along $\partial U$.

The zeros of $F$ on $\Gamma$ are regular points of $C|_\Gamma$; they are isolated, hence finite in number, and none lies on $\partial U$. Let $p_1,\dots,p_N$ be those in $U$ and choose disjoint closed coordinate discs $D_i\subset U\setminus\partial U$ around them. The form $\dd F/F$ is closed on $U\setminus\bigcup_iD_i^\circ$, and Stokes' theorem gives $\int_{\partial U}\dd F/F=\sum_i\int_{\partial D_i}\dd F/F$. Near $p_i$ the map $F$ is a diffeomorphism onto a neighbourhood of $0$, so each term on the right is $\pm2\pi\ii$ when $D_i$ is small. Therefore
\begin{equation}\label{eq:countzeros}
|n|\le N\le\#\{p\in\Gamma:\ F(p)=0\}.
\end{equation}

It remains to count the zeros of $F$ on $\Gamma$. Write $F=\sum a_{ij}t^is^j$ as a Laurent polynomial and put
\[
F^\#(t,s)=\overline{F\bigl(R^2/\bar t,\,R^2/\bar s\bigr)}=\sum\conj{a_{ij}}\,R^{2(i+j)}\,t^{-i}s^{-j},
\]
a Laurent polynomial with exponents in the same box. On $\Gamma$ we have $R^2/\bar t=t$ and $R^2/\bar s=s$, hence $F^\#=\conj F$ there, and every zero $p\in\Gamma$ of $F$ is a common zero of $F$ and $F^\#$ in $(\C^\times)^2$. Let $\iota\colon\Gamma\to(\C^\times)^2$ be the inclusion and $\phi=\phi_1+\ii\phi_2=F\circ\iota$. Then
\[
\iota^*(\dd F\wedge\dd F^\#)=\dd\phi\wedge\dd\conj\phi=-2\ii\,\dd\phi_1\wedge\dd\phi_2 ,
\]
which does not vanish at $p$ because $p$ is a regular point of $\phi\colon\Gamma\to\R^2$. Hence the holomorphic two-form $\dd F\wedge\dd F^\#=(F_tF^\#_s-F_sF^\#_t)\,\dd t\wedge\dd s$ does not vanish at $p$.

Put $A=t^ks^{k'}F$ and $B=t^ks^{k'}F^\#$. These are polynomials of total degree at most $2k+2k'$, they are not zero, and at the common zero $p$ we have $\dd A=t^ks^{k'}\dd F$ and $\dd B=t^ks^{k'}\dd F^\#$, so that $\dd A\wedge\dd B\ne0$ at $p$. Let $H$ be a greatest common divisor of $A$ and $B$, and $A=HA_1$, $B=HB_1$. If $H(p)=0$, then $\dd A=A_1(p)\,\dd H$ and $\dd B=B_1(p)\,\dd H$ at $p$, which contradicts $\dd A\wedge\dd B\ne0$. Hence $H(p)\ne0$ and $A_1(p)=B_1(p)=0$. The polynomials $A_1,B_1$ are coprime of degrees at most $2k+2k'$. If one of them is constant they have no common zero; otherwise B\'ezout's theorem \cite[Section~5.3]{Ful89} bounds the number of their common zeros in $\C^2$ by $\deg A_1\cdot\deg B_1\le(2k+2k')^2$. With \eqref{eq:countzeros} this proves the lemma.
\end{proof}

\section{Differential forms on a double cover}\label{s:forms}
The statements of this section are formal consequences of the rule $2W\,\dd W=\dd P$. They are formulated for a general polynomial $P$ and a torus on which a square root of $P$ is given, so that they apply to both types of series.

\subsection{Setting}\label{ss:setting}
Let $u,y$ be coordinates on $\C^2$ and $P\in\C[u,y]$ a nonzero polynomial. For $F,G\in\C[u,y]$ let
\[
[F,G]=F_uG_y-F_yG_u ,
\]
where subscripts denote partial derivatives. The following data are fixed in this section.
\begin{itemize}
\item[(S1)] A torus $\Gamma=\{(t,s)\in\C^2:\ |t|=|s|=R\}$, $R>0$, oriented by $\dd\arg t\wedge\dd\arg s$.
\item[(S2)] Two Laurent polynomials $u=u(t,s)$ and $y=y(t,s)$ whose Jacobian determinant $u_ty_s-u_sy_t$ is not identically zero. Through them every polynomial in $u,y$ becomes a Laurent polynomial in $t,s$ and a function on $\Gamma$.
\item[(S3)] A smooth function $W\colon\Gamma\to\C$ without zeros such that $W^2=P(u,y)$ on $\Gamma$.
\end{itemize}
Put $\Omega=\dd u\wedge\dd y/W$, a smooth two-form on $\Gamma$. By (S3) the function $P(u,y)$ has no zero on $\Gamma$. For polynomials $F,G$ the identity $\dd F\wedge\dd G=[F,G]\,\dd u\wedge\dd y$ holds on $\Gamma$, and (S3) gives $2W\,\dd W=\dd P$, that is,
\begin{equation}\label{eq:dW}
\dd\Bigl(\frac1W\Bigr)=-\frac{\dd P}{2P\,W}\qquad\text{on }\Gamma .
\end{equation}
A nonzero polynomial $C\in\C[u,y]$ does not vanish identically as a Laurent polynomial in $t,s$, because by (S2) the map $(t,s)\mapsto(u,y)$ has an open image. Its restriction to $\Gamma$ is a trigonometric polynomial in $(\arg t,\arg s)$ with coefficients $a_{ij}R^{i+j}$, not all zero; being real-analytic and not identically zero on the connected manifold $\Gamma$, it has a dense set of non-zeros:
\begin{equation}\label{eq:dense}
\{C\ne0\}\ \text{is dense in }\Gamma\quad\text{for every nonzero }C\in\C[u,y].
\end{equation}

\subsection{Splitting curves}\label{ss:splitting}
The forms that carry the periods are attached to curves along which $P$ is a square up to a constant.

\begin{definition}\label{def:splitting}
A \emph{splitting curve} of $P$ is a triple $\sigma=(C,h,\kappa)$ with $C,h\in\C[u,y]$, $C\ne0$, and $\kappa\in\C$, $\kappa\ne0$, such that $C$ divides $P-\kappa h^2$ in $\C[u,y]$. To $\sigma$ we attach the one-form and the rational function
\begin{equation}\label{eq:betaQ}
\beta_\sigma=\frac hW\,\frac{\dd C}{C}\quad\text{on }\{C\ne0\}\subset\Gamma,\qquad
Q(\sigma)=\frac{2P\,[h,C]-h\,[P,C]}{C}.
\end{equation}
\end{definition}

\begin{lemma}\label{lem:beta}
Let $\sigma=(C,h,\kappa)$ be a splitting curve of $P$ and let $r$ be a square root of $1/\kappa$.
\begin{itemize}
\item[(a)] $Q(\sigma)$ is a polynomial.
\item[(b)] On $\{C\ne0\}$ one has $2P\,\dd\beta_\sigma=Q(\sigma)\,\Omega$. Hence $\dd\beta_\sigma$ extends to the smooth form $Q(\sigma)\Omega/(2P)$ on $\Gamma$.
\item[(c)] The number
\begin{equation}\label{eq:Isigma}
\I(\beta_\sigma):=-\frac1{4\pi\ii}\int_\Gamma\frac{Q(\sigma)}{2P}\,\Omega
\end{equation}
belongs to $r\,\Z$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) Write $P=\kappa h^2+CL_0$ with $L_0\in\C[u,y]$. Since $[C,C]=0$ and the bracket is a derivation in each argument, $[P,C]=2\kappa h\,[h,C]+C\,[L_0,C]$, and therefore
\[
2P\,[h,C]-h\,[P,C]=2CL_0\,[h,C]-hC\,[L_0,C]=C\,\bigl(2L_0[h,C]-h[L_0,C]\bigr).
\]

(b) By \eqref{eq:dW}, $\dd(h/W)=\dd h/W-h\,\dd P/(2PW)$. Since $\dd(\dd C/C)=0$,
\[
\dd\beta_\sigma=\dd\Bigl(\frac hW\Bigr)\wedge\frac{\dd C}{C}=\frac{2P\,\dd h\wedge\dd C-h\,\dd P\wedge\dd C}{2P\,C\,W}
=\frac{2P[h,C]-h[P,C]}{2P\,C}\cdot\frac{\dd u\wedge\dd y}{W}.
\]

(c) Apply Lemma~\ref{lem:winding} to the functions $C$, $f=h/W$ and $L=-L_0/(\kappa W^2)$ on $\Gamma$. They are smooth because $W$ has no zeros, the set $\{C\ne0\}$ is dense by \eqref{eq:dense}, and
\[
f^2-r^2=\frac{h^2}{P}-\frac1\kappa=\frac{\kappa h^2-P}{\kappa P}=C\,L .
\]
The form $\beta$ of that lemma is $\beta_\sigma$, and by (b) its extended differential is $Q(\sigma)\Omega/(2P)$.
\end{proof}

\subsection{Exact forms}\label{ss:exact}
The second kind of form is smooth on the whole torus and contributes nothing to the integral.

\begin{lemma}\label{lem:eta}
Let $g=y-e_0$ with $e_0\in\C$, let $\ell\ge0$ be an integer and $A,B\in\C[u,y]$. Assume that $g$ has no zero on $\Gamma$ if $\ell\ge1$. Then
\[
\eta=\frac{A\,\dd u+B\,\dd y}{g^{\ell}\,W}
\]
is a smooth one-form on $\Gamma$, $\int_\Gamma\dd\eta=0$, and
\begin{equation}\label{eq:E}
2P\,g^{\ell}\,\dd\eta=E_\ell(A,B)\,\Omega,\qquad E_\ell(A,B)=2P\,(B_u-A_y)-B\,P_u+A\,P_y+\frac{2\ell\,P\,A}{g}.
\end{equation}
\end{lemma}

\begin{proof}
The form is smooth since $g^\ell W$ has no zeros, and $\int_\Gamma\dd\eta=0$ by Stokes' theorem on the closed surface $\Gamma$. With $\omega=A\,\dd u+B\,\dd y$ we have $\dd\omega=(B_u-A_y)\,\dd u\wedge\dd y$, and by \eqref{eq:dW}
\[
\dd\Bigl(\frac1{g^\ell W}\Bigr)=-\frac{\ell\,\dd y}{g^{\ell+1}W}-\frac{P_u\,\dd u+P_y\,\dd y}{2P\,g^\ell W}.
\]
Since $\dd y\wedge\omega=-A\,\dd u\wedge\dd y$ and $(P_u\,\dd u+P_y\,\dd y)\wedge\omega=(BP_u-AP_y)\,\dd u\wedge\dd y$,
\[
\dd\eta=\dd\Bigl(\frac1{g^\ell W}\Bigr)\wedge\omega+\frac{\dd\omega}{g^\ell W}
=\Bigl(\frac{\ell A}{g}-\frac{BP_u-AP_y}{2P}+B_u-A_y\Bigr)\frac{\dd u\wedge\dd y}{g^\ell W},
\]
which is \eqref{eq:E} after multiplication by $2Pg^\ell$.
\end{proof}

\subsection{Polynomial weights}\label{ss:euler}
The weight of a series enters through an elementary generating function.

\begin{lemma}\label{lem:euler}
Define rational functions $R_j(q)$, $j\ge0$, by $R_0=1$ and
\begin{equation}\label{eq:Rj}
R_{j+1}=q\,R_j'+\frac{q}{2(1-q)}\,R_j ,
\end{equation}
and for a polynomial $V(n)=\sum_jv_jn^j$ put $R_V=\sum_jv_jR_j$. Then:
\begin{itemize}
\item[(a)] $R_j$ is a polynomial of degree $j$ in $1/(1-q)$; in particular $(1-q)^{\deg V}R_V$ is a polynomial in $q$;
\item[(b)] for $|q|<1$,
\begin{equation}\label{eq:genf}
\sum_{n=0}^{\infty}\bc{n}V(n)\Bigl(\frac q4\Bigr)^{n}=\frac{R_V(q)}{\sqrt{1-q}},
\end{equation}
and the convergence is uniform on $|q|\le\rho$ for every $\rho<1$;
\item[(c)] $R_1=\dfrac{q}{2(1-q)}$, so that $R_V=v_0+\dfrac{v_1\,q}{2(1-q)}$ for $V(n)=v_0+v_1n$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) With $w=1/(1-q)$ we have $q\,\dd/\dd q=(w^2-w)\,\dd/\dd w$ and $q/(2(1-q))=(w-1)/2$, so \eqref{eq:Rj} reads $R_{j+1}=(w^2-w)\,\dd R_j/\dd w+\frac12(w-1)R_j$. If $R_j$ is a polynomial in $w$ of degree $j$ with leading coefficient $\alpha_j$, then $R_{j+1}$ has degree $j+1$ with leading coefficient $(j+\frac12)\alpha_j\ne0$.

(b) For $j=0$ this is the binomial series $(1-q)^{-1/2}=\sum_n\binom{2n}{n}(q/4)^n$. Let $\vartheta=q\,\dd/\dd q$. Then $\vartheta\bigl(R_j(1-q)^{-1/2}\bigr)=R_{j+1}(1-q)^{-1/2}$ by \eqref{eq:Rj}, while $\vartheta$ multiplies the $n$-th term of the series by $n$. Induction on $j$ gives \eqref{eq:genf} for $V=n^j$, and the general case follows by linearity. Uniform convergence follows from $\binom{2n}{n}\le4^n$.

(c) is the case $j=0$ of \eqref{eq:Rj}.
\end{proof}

\subsection{The period formula}\label{ss:period}
The three preceding lemmas combine into the statement used for all seven series.

\begin{proposition}[Period formula]\label{prop:period}
In the setting \textup{(S1)--(S3)}, let $q\in\C[u,y]$ with $|q|<1$ on $\Gamma$, let $V$ be a polynomial, $D\in\C$ nonzero, $\ell\ge0$ an integer and $g=y-e_0$ without zeros on $\Gamma$ if $\ell\ge1$. Let $\sigma_1,\dots,\sigma_N$ be splitting curves of $P$, $c_1,\dots,c_N\in\C$ and $A,B\in\C[u,y]$. Suppose that the identity of rational functions
\begin{equation}\label{eq:cert}
\frac{2P\,g^{\ell}}{D}\,R_V(q)+E_\ell(A,B)+g^{\ell}\sum_{j=1}^{N}c_j\,Q(\sigma_j)=0
\end{equation}
holds in $\C(u,y)$. Then
\begin{equation}\label{eq:period}
\int_\Gamma R_V(q)\,\Omega=4\pi\ii\,D\sum_{j=1}^{N}c_j\,\I(\beta_{\sigma_j}),\qquad \I(\beta_{\sigma_j})\in\frac1{\sqrt{\kappa_j}}\,\Z .
\end{equation}
\end{proposition}

\begin{proof}
On $\Gamma$ the functions $P$, $g^\ell$ and $1-q$ have no zeros, so all terms of \eqref{eq:cert} are smooth functions on $\Gamma$. Multiply \eqref{eq:cert} by $D\,\Omega/(2Pg^\ell)$. By Lemma~\ref{lem:beta}(b) and Lemma~\ref{lem:eta},
\[
R_V(q)\,\Omega+D\,\dd\eta+D\sum_jc_j\,\dd\beta_{\sigma_j}=0
\]
as smooth two-forms on $\Gamma$. Integration over $\Gamma$ gives \eqref{eq:period}, because $\int_\Gamma\dd\eta=0$ and $\int_\Gamma\dd\beta_{\sigma_j}=-4\pi\ii\,\I(\beta_{\sigma_j})$ by \eqref{eq:Isigma}. The last assertion is Lemma~\ref{lem:beta}(c).
\end{proof}

An identity \eqref{eq:cert} will be called a \emph{certificate} for the weight $V$. It is an identity between explicit rational functions, and by Lemma~\ref{lem:euler}(a) it becomes an identity between polynomials after multiplication by a power of $1-q$; in the applications $1-q$ divides $P$ and no multiplication is needed for linear weights.

\section{The series of type X}\label{s:X}
This section proves Theorem~\ref{thm:A}. The three parameter sets are listed in Table~\ref{tab:X}; for a polynomial $V$ and a row $i$ of the table put
\begin{equation}\label{eq:SX}
\SX_i[V]=\sum_{n=0}^{\infty}V(n)\bc{n}\frac{T_n(b,c)\,T_{2n}(d,l)}{m^{n}} .
\end{equation}
Theorem~\ref{thm:A} states that $\pi\,\SX_i[V_i]=K_i$ for the weight $V_i$ and the constant $K_i$ of the table.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}crrrrcccc@{}}\toprule
Row & $b$ & $c$ & $d$ & $l$ & $m$ & $V_i(n)$ & $K_i$ & $\rho$\\\midrule
X1 & $1$ & $-12$ & $8$ & $-3$ & $76^2$ & $24n+5$ & $\sqrt{38(120+73\sqrt3)}/6$ & $7/19$\\
X2 & $8$ & $-9$ & $7$ & $-9$ & $-85^2$ & $585n+136$ & $85\sqrt{255}/6$ & $8/17$\\
X3 & $19$ & $-20$ & $9$ & $-5$ & $-202^2$ & $16n+3$ & $43\sqrt{101}/75$ & $21/101$\\\bottomrule
\end{tabular}
\caption{The three series of type X.}\label{tab:X}
\end{table}

\subsection{The model}\label{ss:modelX}
Fix a row of Table~\ref{tab:X}. Both $c$ and $l$ are negative; let $\gamma=\sqrt{-c}$, $\lambda=\sqrt{-l}$ and $\jj=\ii\lambda$, so that $\jj^2=l$. For $(t,s)\in(\C^\times)^2$ put
\begin{equation}\label{eq:xyX}
x=b+\ii\gamma\,(t+t^{-1}),\qquad y=d+\jj\,(s+s^{-1}),\qquad X=x\,y^2,\qquad q=\frac{4X}{m},
\end{equation}
and define the polynomials
\begin{equation}\label{eq:PX}
G=(y-d)^2-4l,\qquad P=\bigl(X^2-2b\,Xy^2+(b^2-4c)\,y^4\bigr)\,G\,\Bigl(1-\frac{4X}{m}\Bigr)\in\Q[X,y].
\end{equation}
The coordinates of Section~\ref{s:forms} are $(u,y)=(X,y)$.

\begin{lemma}\label{lem:modelX}
For each row of Table~\ref{tab:X} the following holds.
\begin{itemize}
\item[(a)] On the unit torus $|t|=|s|=1$ one has $\Rea y=d$ and $|q|\le\rho$, where $\rho=4\sqrt{b^2-4c}\,(d^2-4l)/|m|$ is the number in the last column of the table.
\item[(b)] There is $\epsilon>0$ such that $|q|<1$ and $y\ne0$ on the torus $\Gamma=\{|t|=|s|=\mathrm{e}^{\epsilon}\}$. On this torus the function
\begin{equation}\label{eq:WX}
W=-\gamma\lambda\;y^2\,(t-t^{-1})(s-s^{-1})\sqrt{1-q}
\end{equation}
is smooth, has no zeros, and satisfies $W^2=P(X,y)$. The data $\Gamma$, $(X,y)$, $W$ satisfy \textup{(S1)--(S3)}, and
\begin{equation}\label{eq:OmegaX}
\Omega=\frac{\dd X\wedge\dd y}{W}=\frac1{\sqrt{1-q}}\,\frac{\dd t}{t}\wedge\frac{\dd s}{s}.
\end{equation}
\item[(c)] For every polynomial $V$ the series \eqref{eq:SX} converges absolutely, its $n$-th term is bounded in absolute value by $|V(n)|\rho^n$, and
\begin{equation}\label{eq:intX}
\int_\Gamma R_V(q)\,\Omega=-4\pi^2\,\SX_i[V].
\end{equation}
\end{itemize}
\end{lemma}

\begin{proof}
(a) For $|t|=1$ write $t=\mathrm e^{\ii\theta}$; then $x=b+2\ii\gamma\cos\theta$ and $|x|^2=b^2+4\gamma^2\cos^2\theta\le b^2-4c$. In the same way $y=d+2\ii\lambda\cos\theta'$ has real part $d$ and $|y|^2\le d^2-4l$. Hence $|q|=4|x||y|^2/|m|\le\rho$. The values $b^2-4c=49,100,441$ and $d^2-4l=76,85,101$ give $\rho=\frac{4\cdot7\cdot76}{76^2}=\frac7{19}$, $\frac{4\cdot10\cdot85}{85^2}=\frac8{17}$ and $\frac{4\cdot21\cdot101}{202^2}=\frac{21}{101}$.

(b) By (a) and $d\ne0$, the continuous functions $|q|$ and $|y|$ satisfy $|q|<1$ and $|y|>0$ on the unit torus, hence on $\{|t|=|s|=\mathrm e^{\epsilon}\}$ for all sufficiently small $\epsilon>0$. Fix such an $\epsilon$. On $\Gamma$ the factors $t-t^{-1}$ and $s-s^{-1}$ have no zeros since $|t|,|s|>1$, and $\sqrt{1-q}$ is smooth and nonzero since $|q|<1$; hence $W$ is smooth without zeros. From \eqref{eq:xyX},
\[
-\gamma^2(t-t^{-1})^2=-\gamma^2(t+t^{-1})^2+4\gamma^2=(x-b)^2-4c,\qquad -\lambda^2(s-s^{-1})^2=(y-d)^2-4l=G,
\]
so that $W^2=y^4\,\bigl((x-b)^2-4c\bigr)\,G\,(1-q)$, and $y^4\bigl((x-b)^2-4c\bigr)=X^2-2bXy^2+(b^2-4c)y^4$. Thus $W^2=P(X,y)$. Further $\dd x=\ii\gamma\,(t-t^{-1})\,\dd t/t$, $\dd y=\ii\lambda\,(s-s^{-1})\,\dd s/s$ and $\dd X\wedge\dd y=y^2\,\dd x\wedge\dd y$, whence
\[
\dd X\wedge\dd y=-\gamma\lambda\,y^2\,(t-t^{-1})(s-s^{-1})\,\frac{\dd t}{t}\wedge\frac{\dd s}{s},
\]
which gives \eqref{eq:OmegaX} and shows that the Jacobian determinant of $(X,y)$ with respect to $(t,s)$ is not identically zero.

(c) The Laurent polynomial $X^n=x^ny^{2n}$ has constant term $\CT_t(x^n)\cdot\CT_s(y^{2n})$. Substituting $z=\ii\gamma t$ in \eqref{eq:T} gives $T_n(b,c)=\CT_z\bigl((z+b+c/z)^n\bigr)=\CT_t(x^n)$, and likewise $T_{2n}(d,l)=\CT_s(y^{2n})$. Hence
\begin{equation}\label{eq:CTX}
\CT(X^n)=T_n(b,c)\,T_{2n}(d,l).
\end{equation}
A constant term is the mean value over the unit torus, so $|T_n(b,c)T_{2n}(d,l)|\le(\rho|m|/4)^n$ by (a); with $\binom{2n}{n}\le4^n$ this is the asserted bound for the terms of \eqref{eq:SX}. On $\Gamma$ we have $|q|\le\rho'$ for some $\rho'<1$, so by Lemma~\ref{lem:euler}(b) the series $\sum_n\binom{2n}{n}V(n)(X/m)^n$ converges uniformly on $\Gamma$ to $R_V(q)/\sqrt{1-q}$. Integrating term by term against $\frac{\dd t}t\wedge\frac{\dd s}s$ and using \eqref{eq:OmegaX}, \eqref{eq:CT} and \eqref{eq:CTX} gives \eqref{eq:intX}.
\end{proof}

\subsection{A symmetry of the torus}\label{ss:symX}
The polynomial $P$ has rational coefficients, so the complex conjugate of a splitting curve is again a splitting curve. For $F\in\C[X,y]$ let $F^*$ be the polynomial with conjugated coefficients, and for a splitting curve $\sigma=(C,h,\kappa)$ let $\sigma^*=(C^*,h^*,\conj\kappa)$.

\begin{lemma}\label{lem:symX}
In the situation of Lemma~\ref{lem:modelX}, let $\sigma=(C,h,\kappa)$ be a splitting curve of $P$. Then
\begin{equation}\label{eq:symX}
\I(\beta_{\sigma^*})=-\conj{\I(\beta_\sigma)} .
\end{equation}
Consequently:
\begin{itemize}
\item[(i)] if $C,h$ have real coefficients and $\kappa>0$, then $\I(\beta_\sigma)=0$;
\item[(ii)] if $C,h$ have real coefficients and $\kappa<0$, then $\I(\beta_\sigma)=n\,\ii/\sqrt{-\kappa}$ with $n\in\Z$;
\item[(iii)] if $r$ is a square root of $1/\kappa$ and $\I(\beta_\sigma)=n\,r$ with $n\in\Z$, then for every $c\in\C$
\[
c\;\I(\beta_\sigma)+\conj c\;\I(\beta_{\sigma^*})=2\ii\,n\,\Ima(c\,r).
\]
\end{itemize}
\end{lemma}

\begin{proof}
Let $\tau(t,s)=(-\bar t,-\bar s)$. It maps $\Gamma$ to itself, and in the coordinates $(\arg t,\arg s)$ it is $(\theta,\theta')\mapsto(\pi-\theta,\pi-\theta')$; hence $\tau$ is an orientation-preserving diffeomorphism of $\Gamma$. Since $b,d,\gamma,\lambda$ are real,
\[
x\circ\tau=b-\ii\gamma\,\conj{(t+t^{-1})}=\conj x,\qquad y\circ\tau=\conj y,\qquad X\circ\tau=\conj X,\qquad q\circ\tau=\conj q .
\]
Moreover $(t-t^{-1})\circ\tau=-\conj{(t-t^{-1})}$, the same holds for $s$, and $\sqrt{1-\conj q}=\conj{\sqrt{1-q}}$ for the principal branch; with \eqref{eq:WX} this gives $W\circ\tau=\conj W$. For a polynomial $F$ we have $F(\conj X,\conj y)=\conj{F^*(X,y)}$. Therefore, on the dense open set where $C\circ\tau\ne0$,
\[
\tau^*\beta_\sigma=\frac{h(\conj X,\conj y)}{\conj W}\,\frac{\dd\,C(\conj X,\conj y)}{C(\conj X,\conj y)}=\conj{\beta_{\sigma^*}},
\qquad\text{hence}\qquad \tau^*(\dd\beta_\sigma)=\conj{\dd\beta_{\sigma^*}}
\]
for the extended smooth two-forms. Since $\tau$ preserves the orientation, $\int_\Gamma\dd\beta_\sigma=\int_\Gamma\tau^*(\dd\beta_\sigma)=\conj{\int_\Gamma\dd\beta_{\sigma^*}}$. Multiplying by $-1/(4\pi\ii)$, whose conjugate is $1/(4\pi\ii)$, gives \eqref{eq:symX}.

If $\sigma=\sigma^*$, then \eqref{eq:symX} says that $\I(\beta_\sigma)$ is purely imaginary. By Lemma~\ref{lem:beta}(c) it lies in $\kappa^{-1/2}\Z$, which is contained in $\R$ if $\kappa>0$ and in $\ii\R$ if $\kappa<0$; this gives (i) and (ii). For (iii), \eqref{eq:symX} gives $\I(\beta_{\sigma^*})=-n\,\conj r$ and $c\,nr-\conj c\,n\conj r=2\ii n\Ima(cr)$.
\end{proof}

\subsection{The certificates}\label{ss:certX}
For each row we now list a certificate \eqref{eq:cert} with $\ell=0$. All splitting curves but one have the form $C=X-N(y)$, the graph of a polynomial in $y$; in that case the divisibility $C\mid P-\kappa h^2$ means that $P(N(y),y)=\kappa\,h(N(y),y)^2$ identically in $y$. Recall $G=(y-d)^2-4l$ and $\jj^2=l$.

\medskip\noindent\textbf{Row X1.} Here $D=24$, $G=y^{2}-16y+76$, $\jj=\ii\sqrt3$,
\[
A=-\tfrac{1}{36}\,G,\qquad 72\,B=4Xy-74X-141y^{3}+4116y^{2}-44764y+158840 .
\]
There are two curves $\sigma_k=(X-N_k,h_k,\kappa_k)$ and the conjugate $\sigma_2^*$ of the second:
\begin{gather*}
N_1=-21y^{2}+456y-2888,\qquad h_1=\tfrac{1}{7}\,G\,\bigl(7y^{2}-152y+1444\bigr),\qquad \kappa_1=\frac{147}{19},\\
N_2=\bigl(2+\tfrac{11}{3}\jj\bigr)y^{2}+\bigl(-76+\tfrac{76}{3}\jj\bigr)y+1444-\tfrac{1444}{3}\jj,\\
h_2=\tfrac{1}{7}\,G\,\bigl(7y^{2}+\bigl(-190+38\jj\bigr)y-2888-1444\jj\bigr),\qquad \kappa_2=\frac{15-11\jj}{342} .
\end{gather*}
The coefficients are $c_1=\frac{7}{8}$ for $\sigma_1$, $c_2=\frac{5}{96}+\frac{37}{864}\,\jj$ for $\sigma_2$ and $\conj{c_2}$ for $\sigma_2^*$.

\medskip\noindent\textbf{Row X2.} Here $D=1$, $G=y^{2}-14y+85$,
\begin{align*}
612\,A={}&30Xy-255X-4y^{3}-4896y^{2}+87108y-622217,\\
9180\,B={}&900X^{2}+120Xy^{2}+140250Xy-3742125X-32y^{4}\\
&-897940y^{3}+20192328y^{2}+241907450y-788659325 .
\end{align*}
There are three curves with rational coefficients. The first two are graphs $\sigma_k=(X-N_k,h_k,\kappa_k)$:
\begin{gather*}
N_1=\tfrac{50}{9}y^{2}+\tfrac{425}{9}y-\tfrac{7225}{9},\qquad h_1=\tfrac{1}{8}\,G\,\bigl(8y^{2}+68y+1445\bigr),\\
\kappa_1=\frac{1600}{12393},\qquad c_1=\frac{650}{9},\\
N_2=y^{2}+85y,\qquad h_2=\tfrac{1}{2}\,G\,\bigl(2y^{2}+85y\bigr),\qquad \kappa_2=\frac{4}{85},\qquad c_2=-4 .
\end{gather*}
The third curve $\sigma_3=(C_3,h_3,\kappa_3)$ is not a graph over the $y$-line:
\begin{align*}
C_3={}&X\,\bigl(y-\tfrac{17}{2}\bigr)^2+\tfrac{1}{60}\bigl(8y^{4}+748y^{3}+130050y^{2}-1596725y+10440125\bigr),\\
h_3={}&\tfrac{75}{15028}X^{2}y-\tfrac{75}{1768}X^{2}+\tfrac{75}{104}Xy+\tfrac{255}{52}X-\tfrac{1}{11271}y^{5}\\
&+\tfrac{1301}{1326}y^{4}+\tfrac{3541}{78}y^{3}+\tfrac{89675}{312}y^{2}-\tfrac{3128425}{312}y+\tfrac{4298875}{39},\\
\kappa_3={}&-\frac{10816}{1434375},\qquad c_3=-\frac{442}{45} .
\end{align*}

\medskip\noindent\textbf{Row X3.} Here $D=16$, $G=y^{2}-18y+101$, $\jj=\ii\sqrt5$,
\[
A=-\tfrac{83}{300}\,G,\qquad 1200\,B=664Xy-6726X+42197y^{3}-1122947y^{2}+9728219y-22717627 .
\]
There are three curves $\sigma_k=(X-N_k,h_k,\kappa_k)$ and the conjugate $\sigma_3^*$ of the third:
\begin{gather*}
N_1=\tfrac{84}{5}y^{2}+\tfrac{808}{5}y-\tfrac{10201}{5},\qquad h_1=\tfrac{1}{21}\,G\,\bigl(21y^{2}+202y+10201\bigr),\qquad \kappa_1=\frac{1764}{12625},\\
N_2=y^{2}+202y,\qquad h_2=G\,\bigl(y^{2}+101y\bigr),\qquad \kappa_2=\frac{4}{101},\\
N_3=\bigl(69-\tfrac{3}{2}\jj\bigr)y^{2}+\bigl(-1010-505\jj\bigr)y+\tfrac{10201}{2}\jj,\\
h_3=\tfrac{1}{315}\,G\,\bigl(315y^{2}+\bigl(-5050-4444\jj\bigr)y-51005+40804\jj\bigr),\qquad \kappa_3=\frac{13950-1125\jj}{808} .
\end{gather*}
The coefficients are $c_1=-\frac{259}{400}$, $c_2=-\frac{1}{300}$, and $c_3=-\frac{2709}{320}$ for both $\sigma_3$ and $\sigma_3^*$.

\begin{proposition}[Certificates for type X]\label{prop:certX}
For each row of Table~\ref{tab:X}, the triples listed above are splitting curves of the polynomial $P$ of \eqref{eq:PX}, and with $q=4X/m$, $\ell=0$ and $V=V_i$ the identity \eqref{eq:cert} holds:
\begin{equation}\label{eq:certX}
\frac{2P}{D}\Bigl(v_0+\frac{v_1\,q}{2(1-q)}\Bigr)+E_0(A,B)+\sum_{\sigma}c_\sigma\,Q(\sigma)=0,
\end{equation}
where $V_i(n)=v_0+v_1n$ and the sum runs over the curves of the row, conjugates included.
\end{proposition}

\begin{proof}
All statements are identities between polynomials in $X,y$ with coefficients in $\Q(\jj)$; they are verified by the program (Block~1). In detail: the divisibility is checked by substituting $X=N_k(y)$ in $P-\kappa_kh_k^2$ and reducing modulo $\jj^2=l$, and for the curve $\sigma_3$ of the row X2 by division with remainder. The polynomials $Q(\sigma)$ are computed from \eqref{eq:betaQ}. The first term of \eqref{eq:certX} is the polynomial $\frac1D\,\frac{P}{1-q}\bigl(2v_0(1-q)+v_1q\bigr)$, because $1-q$ divides $P$. For a conjugate pair the sum $c\,Q(\sigma)+\conj c\,Q(\sigma^*)$ has rational coefficients. The left-hand side of \eqref{eq:certX} is then expanded and found to be the zero polynomial.
\end{proof}

\subsection{The lattices}\label{ss:latticeX}
Proposition~\ref{prop:period} and the symmetry reduce each series to one unknown integer.

\begin{proposition}\label{prop:latticeX}
There are integers $n_1,n_2,n_3$ such that
\[
\pi\,\SX_1[V_1]=n_1\,K_1,\qquad \pi\,\SX_2[V_2]=n_2\,\frac{K_2}{2},\qquad \pi\,\SX_3[V_3]=n_3\,K_3 .
\]
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:certX}, Proposition~\ref{prop:period} and \eqref{eq:intX}, $-4\pi^2\,\SX_i[V_i]=4\pi\ii\,D\sum_\sigma c_\sigma\,\I(\beta_\sigma)$, that is,
\begin{equation}\label{eq:piX}
\pi\,\SX_i[V_i]=-\ii\,D\sum_\sigma c_\sigma\,\I(\beta_\sigma).
\end{equation}
The curves with rational coefficients and $\kappa>0$ contribute nothing by Lemma~\ref{lem:symX}(i). These are $\sigma_1$ in the row X1 and $\sigma_1,\sigma_2$ in the rows X2 and X3.

\emph{Row X1.} We have $1/\kappa_2=\frac{342}{15-11\jj}=\frac{57}{98}\,(15+11\,\ii\sqrt3)$, of absolute value $\frac{57}{98}\sqrt{588}=\frac{57\sqrt3}{7}$. Let $r=u_0+\ii v_0$ be the square root of $1/\kappa_2$ in the first quadrant. From $u_0^2-v_0^2=\frac{855}{98}$, $u_0^2+v_0^2=\frac{57\sqrt3}{7}$ and $2u_0v_0=\frac{627\sqrt3}{98}$,
\begin{equation}\label{eq:u0v0}
u_0^2=\frac{57\sqrt3}{14}+\frac{855}{196},\qquad v_0^2=\frac{57\sqrt3}{14}-\frac{855}{196},\qquad u_0v_0=\frac{627\sqrt3}{196},\qquad u_0,v_0>0 .
\end{equation}
By Lemma~\ref{lem:beta}(c), $\I(\beta_{\sigma_2})=n\,r$ with $n\in\Z$. By \eqref{eq:piX} and Lemma~\ref{lem:symX}(iii) with $c_2=\frac5{96}+\frac{37\sqrt3}{864}\,\ii$,
\[
\pi\,\SX_1[V_1]=-24\,\ii\cdot2\ii\,n\,\Ima(c_2r)=48\,n\,\Bigl(\frac5{96}\,v_0+\frac{37\sqrt3}{864}\,u_0\Bigr)=n\,\Bigl(\frac52\,v_0+\frac{37\sqrt3}{18}\,u_0\Bigr).
\]
The bracket is positive, and by \eqref{eq:u0v0} its square is
\begin{align*}
\frac{25}{4}\,v_0^2+\frac{1369}{108}\,u_0^2+\frac{185\sqrt3}{18}\,u_0v_0
&=\frac{57\sqrt3}{14}\cdot\frac{511}{27}+\frac{855}{196}\cdot\frac{347}{54}+\frac{115995}{1176}\\
&=\frac{1387\sqrt3}{18}+\frac{380}{3}=\frac{38\,(120+73\sqrt3)}{36}.
\end{align*}
Hence the bracket equals $K_1$.

\emph{Row X2.} Only $\sigma_3$ remains; it has rational coefficients and $\kappa_3<0$. By Lemma~\ref{lem:symX}(ii), $\I(\beta_{\sigma_3})=n\,\ii/\sqrt{-\kappa_3}$ with $n\in\Z$, and $\sqrt{-\kappa_3}=\sqrt{10816/1434375}=\frac{104}{75\sqrt{255}}$. By \eqref{eq:piX} with $D=1$,
\[
\pi\,\SX_2[V_2]=\frac{c_3\,n}{\sqrt{-\kappa_3}}=-\frac{442}{45}\cdot\frac{75\sqrt{255}}{104}\,n=-\frac{85\sqrt{255}}{12}\,n=-n\,\frac{K_2}{2}.
\]

\emph{Row X3.} Here $13950^2+5\cdot1125^2=14175^2$, so that $1/\kappa_3=\frac{808}{13950-1125\jj}=\frac{808\,(13950+1125\,\ii\sqrt5)}{14175^2}$ has absolute value $\frac{808}{14175}$ and real part $\frac{808}{14175}\cdot\frac{62}{63}$. Let $r=u_0+\ii v_0$ be its square root in the first quadrant; then
\[
v_0^2=\frac12\Bigl(\frac{808}{14175}-\frac{808}{14175}\cdot\frac{62}{63}\Bigr)=\frac{404}{893025},\qquad v_0=\frac{2\sqrt{101}}{945}.
\]
With $\I(\beta_{\sigma_3})=n\,r$ and the real coefficient $c_3=-\frac{2709}{320}$, \eqref{eq:piX} and Lemma~\ref{lem:symX}(iii) give
\[
\pi\,\SX_3[V_3]=-16\,\ii\cdot2\ii\,n\,c_3\,v_0=-\frac{2709}{10}\cdot\frac{2\sqrt{101}}{945}\,n=-\frac{43\sqrt{101}}{75}\,n=-n\,K_3 .
\]
In each row the integer of the statement is $n$ or $-n$.
\end{proof}

\subsection{Rational enclosures and the proof of Theorem~\ref{thm:A}}\label{ss:proofA}
The integers of Proposition~\ref{prop:latticeX} are found from eleven terms of each series. For $N\ge0$ let $S_N$ be the partial sum of \eqref{eq:SX} over $0\le n\le N$ with $V=V_i$. For $0<\rho<1$ and $v_0,v_1\ge0$,
\begin{equation}\label{eq:tail}
\sum_{n>N}(v_0+v_1n)\,\rho^{n}=\rho^{N+1}\Bigl(\frac{v_0+v_1(N+1)}{1-\rho}+\frac{v_1\,\rho}{(1-\rho)^2}\Bigr)=:B_N(\rho;v_0,v_1).
\end{equation}

\begin{lemma}\label{lem:enclX}
For the three rows of Table~\ref{tab:X}, the rational numbers $S_{10}$ and $B_{10}=B_{10}(\rho;v_0,v_1)$ and the constants $K_i$ satisfy $L<S_{10}-B_{10}<S_{10}+B_{10}<U$ and $K_i\in J_i$ with the following values.
\begin{center}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}ccccccc@{}}\toprule
Row & $\rho$ & $S_{10}$ & $B_{10}$ & $L$ & $U$ & $J_i$\\\midrule
X1 & $\tfrac{7}{19}$ & $5.133860$ & $7.61\cdot10^{-3}$ & $5$ & $6$ & $(16,17)$\\
X2 & $\tfrac{8}{17}$ & $71.998756$ & $3.36$ & $68$ & $76$ & $(226,227)$\\
X3 & $\tfrac{21}{101}$ & $1.834079$ & $7.26\cdot10^{-6}$ & $\tfrac95$ & $\tfrac{19}{10}$ & $(\tfrac{11}2,6)$\\
\bottomrule
\end{tabular}
\end{center}
Consequently $L<\SX_i[V_i]<U$.
\end{lemma}

\begin{proof}
The numbers $S_{10}$ are computed from \eqref{eq:T} and $B_{10}$ from \eqref{eq:tail} in rational arithmetic, and the inequalities between rational numbers are verified by the program (Block~1); the decimal values in the table are rounded. By Lemma~\ref{lem:modelX}(c), $|\SX_i[V_i]-S_{10}|\le B_{10}$. For the last column, $1.73<\sqrt3<1.74$ gives $259.9<K_1^2<260.8$, while $K_2^2=\frac{7225\cdot255}{36}=51177.08\ldots$ and $K_3^2=\frac{1849\cdot101}{5625}=33.19\ldots$; the squares of the endpoints of $J_i$ are $256,289$; $51076,51529$; and $30.25,36$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
By Lemma~\ref{lem:enclX} and $3.14<\pi<3.15$ (see \eqref{eq:pibounds} below),
\[
\frac{3.14\,L}{\sup J_i}<\frac{\pi\,\SX_i[V_i]}{K_i}<\frac{3.15\,U}{\inf J_i},
\]
and the outer quantities are $0.923\ldots$ and $1.181\ldots$ for X1, $0.940\ldots$ and $1.059\ldots$ for X2, $0.942$ and $1.088\ldots$ for X3. In every case the quotient lies strictly between $\frac12$ and $\frac32$. By Proposition~\ref{prop:latticeX} it belongs to $\frac12\Z$. Hence it equals $1$, which is \eqref{eq:X1}, \eqref{eq:X2} and \eqref{eq:X3}.
\end{proof}

The proof also determines the periods themselves.

\begin{proposition}[Periods for type X]\label{prop:periodsX}
In the notation of the proof of Proposition~\ref{prop:latticeX}, where $r$ denotes the square root of $1/\kappa$ in the first quadrant:
\begin{itemize}
\item[(X1)] $\I(\beta_{\sigma_1})=0$ and $\I(\beta_{\sigma_2})=r$;
\item[(X2)] $\I(\beta_{\sigma_1})=\I(\beta_{\sigma_2})=0$ and $\I(\beta_{\sigma_3})=-2\,\ii/\sqrt{-\kappa_3}$;
\item[(X3)] $\I(\beta_{\sigma_1})=\I(\beta_{\sigma_2})=0$ and $\I(\beta_{\sigma_3})=-r$.
\end{itemize}
\end{proposition}

\begin{proof}
In the proof of Proposition~\ref{prop:latticeX} the sum is $nK_1$, $-nK_2/2$ and $-nK_3$, where $n$ is the integer with $\I(\beta_\sigma)=n\,r$, respectively $\I(\beta_{\sigma_3})=n\,\ii/\sqrt{-\kappa_3}$. By Theorem~\ref{thm:A} the sum is $K_i$, so $n=1,-2,-1$.
\end{proof}

\section{The series of type IX}\label{s:IX}
This section proves Theorems~\ref{thm:B} and~\ref{thm:C}. The two parameter sets are listed in Table~\ref{tab:IX}; for a polynomial $V$ and a row $i$ put
\begin{equation}\label{eq:SI}
\SI_i[V]=\sum_{n=0}^{\infty}V(n)\bc{n}\frac{T_n(b,c)\,T_{n}(d,l)}{3136^{n}} .
\end{equation}
Theorem~\ref{thm:B} states that $\pi\,\SI_i[V_i]=K_i$ with $V_i$, $K_i$ from the table, and Theorem~\ref{thm:C} evaluates $\pi\,\SI_i[V_i^*]$ for the quintic weights $V_i^*(n)=n^3P_i(n)$.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}crrrrccc@{}}\toprule
Row & $b$ & $c$ & $d$ & $l$ & $V_i(n)$ & $K_i$ & $\rho$\\\midrule
IX1 & $14$ & $1$ & $17$ & $16$ & $4290n+367$ & $5390$ & $25/49$\\
IX2 & $2$ & $81$ & $14$ & $81$ & $540n+137$ & $98\,(10+7\sqrt5)/3$ & $40/49$\\\bottomrule
\end{tabular}
\caption{The two parameter sets of type IX.}\label{tab:IX}
\end{table}

\subsection{The model}\label{ss:modelIX}
Fix a row of Table~\ref{tab:IX}. Now $c$ and $l$ are squares of positive integers. For $(t,s)\in(\C^\times)^2$ put
\begin{equation}\label{eq:xyIX}
x=b+\sqrt c\,(t+t^{-1}),\qquad z=d+\sqrt l\,(s+s^{-1}),\qquad y=x\,z,\qquad q=\frac{y}{784},\qquad g=y-784,
\end{equation}
and define
\begin{equation}\label{eq:PIX}
P=\bigl((x-b)^2-4c\bigr)\,\bigl((y-dx)^2-4l\,x^2\bigr)\,g\in\Q[x,y].
\end{equation}
The coordinates of Section~\ref{s:forms} are $(u,y)=(x,y)$, and $1-q=-g/784$.

\begin{lemma}\label{lem:modelIX}
For each row of Table~\ref{tab:IX} the following holds.
\begin{itemize}
\item[(a)] On the unit torus $|t|=|s|=1$ the functions $x,z$ are real and $|q|\le\rho$, where $\rho=(b+2\sqrt c)(d+2\sqrt l)/784$ is the number in the last column of the table.
\item[(b)] There is $\epsilon>0$ such that $|q|<1$ and $x\ne0$ on the torus $\Gamma=\{|t|=|s|=\mathrm{e}^{\epsilon}\}$. On this torus the function
\begin{equation}\label{eq:WIX}
W=28\,\ii\,\sqrt{cl}\;x\,(t-t^{-1})(s-s^{-1})\sqrt{1-q}
\end{equation}
is smooth, has no zeros, and satisfies $W^2=P(x,y)$; the function $g$ has no zeros on $\Gamma$. The data $\Gamma$, $(x,y)$, $W$ satisfy \textup{(S1)--(S3)}, and
\begin{equation}\label{eq:OmegaIX}
\Omega=\frac{\dd x\wedge\dd y}{W}=\frac1{28\,\ii\,\sqrt{1-q}}\,\frac{\dd t}{t}\wedge\frac{\dd s}{s}.
\end{equation}
\item[(c)] For every polynomial $V$ the series \eqref{eq:SI} converges absolutely, its $n$-th term is bounded in absolute value by $|V(n)|\rho^n$, and
\begin{equation}\label{eq:intIX}
\int_\Gamma R_V(q)\,\Omega=\frac{\ii\,\pi^2}{7}\,\SI_i[V].
\end{equation}
\end{itemize}
\end{lemma}

\begin{proof}
(a) For $t=\mathrm e^{\ii\theta}$ we have $x=b+2\sqrt c\cos\theta$, so $x$ is real and $|x|\le b+2\sqrt c$; likewise $|z|\le d+2\sqrt l$. The products are $16\cdot25=400$ and $20\cdot32=640$, and $400/784=25/49$, $640/784=40/49$.

(b) By (a), $|q|<1$ on the unit torus and hence on $\{|t|=|s|=\mathrm e^\epsilon\}$ for small $\epsilon>0$. In the row IX1, $x\ge12$ on the unit torus, so $x\ne0$ on these tori for small $\epsilon$. In the row IX2, $x=(9t^2+2t+9)/t$ vanishes only at $t=(-1\pm4\ii\sqrt5)/9$, two points of the unit circle; thus $x\ne0$ whenever $|t|\ne1$. Fix $\epsilon$ accordingly. Then $W$ is smooth without zeros on $\Gamma$, and $g=-784\,(1-q)$ has no zeros. From \eqref{eq:xyIX},
\[
c\,(t-t^{-1})^2=(x-b)^2-4c,\qquad l\,x^2\,(s-s^{-1})^2=x^2\bigl((z-d)^2-4l\bigr)=(y-dx)^2-4l\,x^2,
\]
and $(28\ii)^2(1-q)=g$; multiplying these gives $W^2=P(x,y)$. Since $\dd x=\sqrt c\,(t-t^{-1})\,\dd t/t$, $\dd z=\sqrt l\,(s-s^{-1})\,\dd s/s$ and $\dd y=z\,\dd x+x\,\dd z$,
\[
\dd x\wedge\dd y=x\,\dd x\wedge\dd z=\sqrt{cl}\;x\,(t-t^{-1})(s-s^{-1})\,\frac{\dd t}{t}\wedge\frac{\dd s}{s},
\]
which gives \eqref{eq:OmegaIX} and (S2).

(c) As in the proof of Lemma~\ref{lem:modelX}(c), $\CT(y^n)=\CT_t(x^n)\,\CT_s(z^n)=T_n(b,c)\,T_n(d,l)$, this number is bounded in absolute value by $(784\rho)^n$, and $(q/4)^n=y^n/3136^n$. Lemma~\ref{lem:euler}(b), \eqref{eq:OmegaIX} and \eqref{eq:CT} give
\[
\int_\Gamma R_V(q)\,\Omega=\frac{1}{28\,\ii}\cdot(-4\pi^2)\,\SI_i[V]=\frac{\ii\,\pi^2}{7}\,\SI_i[V]. \qedhere
\]
\end{proof}

\subsection{A symmetry of the torus}\label{ss:symIX}
For type IX all data are real, and the relevant symmetry is the complex conjugation of both variables.

\begin{lemma}\label{lem:symIX}
In the situation of Lemma~\ref{lem:modelIX}, let $\sigma=(C,h,\kappa)$ be a splitting curve of $P$ such that $C$ and $h$ have real coefficients. Then $\I(\beta_\sigma)$ is real. Consequently $\I(\beta_\sigma)=0$ if $\kappa<0$, and $\I(\beta_\sigma)=n/\sqrt\kappa$ with $n\in\Z$ if $\kappa>0$.
\end{lemma}

\begin{proof}
Let $\tau(t,s)=(\bar t,\bar s)$, an orientation-preserving diffeomorphism of $\Gamma$ (it reverses both angles). Then $x\circ\tau=\conj x$, $y\circ\tau=\conj y$, $q\circ\tau=\conj q$ and $(t-t^{-1})\circ\tau=\conj{(t-t^{-1})}$, so \eqref{eq:WIX} gives $W\circ\tau=-\conj W$, the sign coming from the factor $\ii$. As in the proof of Lemma~\ref{lem:symX}, this yields $\tau^*\beta_\sigma=-\conj{\beta_\sigma}$ and $\int_\Gamma\dd\beta_\sigma=-\conj{\int_\Gamma\dd\beta_\sigma}$. Thus $\int_\Gamma\dd\beta_\sigma$ is purely imaginary and $\I(\beta_\sigma)$ is real. By Lemma~\ref{lem:beta}(c), $\I(\beta_\sigma)\in\kappa^{-1/2}\Z$, which meets $\R$ only in $0$ when $\kappa<0$.
\end{proof}

\subsection{Six conics and four certificates}\label{ss:certIX}
Each row uses three splitting curves $\sigma_j=(C_j,h_j,\kappa_j)$, $j=1,2,3$, which are conics in the $(x,y)$-plane. The same three conics serve for the linear and for the quintic weight of the row. Recall $g=y-784$.

\medskip\noindent\textbf{Row IX1.}
\begin{gather*}
C_1=x^{2}-2xy+2688x+y^{2}-384y,\qquad \kappa_1=-\tfrac{1}{12},\\
h_1=xy^{2}-5308xy+3931200x-y^{3}+1852y^{2}-562752y,\\
C_2=xy+240x-16y+256,\qquad h_2=-15x^{2}-92x+4y+128,\qquad \kappa_2=-1024,\\
C_3=25x^{2}-1084x-4y+12544,\qquad h_3=-g\,(31x+y-896),\qquad \kappa_3=\tfrac{4}{25} .
\end{gather*}
The coefficient vectors for the weights $V_1$ and $V_1^*$ are
\begin{align*}
c&=\bigl(\tfrac{7}{4},\ 1470,\ 77\bigr),\\
c^*&=\Bigl(-\frac{8527823845807071342391253}{320},\ -\frac{7397486950439609182620098631}{2048},\\
&\hphantom{{}=\Bigl(}-\frac{10094625109546871431151537}{240}\Bigr),
\end{align*}
and for the linear weight
\[
A=\tfrac{7}{2}\,(6300x-y^{2}+5940y-3351488),\qquad B=\tfrac{7}{2}\,(334x+y^{2}-1638y+279808) .
\]

\medskip\noindent\textbf{Row IX2.}
\begin{gather*}
C_1=32xy-6656x-y^{2}+352y-112896,\qquad \kappa_1=\tfrac{9}{512},\\
h_1=-2048x^{2}-37888x-y^{2}+3296y+188160,\\
C_2=32x^{2}-xy+6272x-16y-141120,\qquad h_2=-g\,(x-20),\qquad \kappa_2=6480,\\
C_3=x^{2}+176x-9y+3136,\qquad h_3=-g\,(24x-y+448),\qquad \kappa_3=9 .
\end{gather*}
The coefficient vectors for the weights $V_2$ and $V_2^*$ are
\begin{align*}
c&=\bigl(\tfrac{7}{16},\ 1470,\ -35\bigr),\\
c^*&=\Bigl(\frac{1722168556147168507}{4860},\ -\frac{232138237384133897425}{324},\ \frac{7013649181248175382}{243}\Bigr),
\end{align*}
and for the linear weight
\[
A=14\,(64x+73y-24240),\qquad B=\tfrac{7}{8}\,(-144x+41y-37040) .
\]

\begin{proposition}[Certificates for type IX]\label{prop:certIX}
For each row of Table~\ref{tab:IX} the three triples $\sigma_j=(C_j,h_j,\kappa_j)$ are splitting curves of the polynomial $P$ of \eqref{eq:PIX}. With $q=y/784$ and $D=1$ the following certificates \eqref{eq:cert} hold.
\begin{itemize}
\item[(i)] For the linear weight $V_i(n)=v_0+v_1n$, with $\ell=0$ and the vector $c$ and polynomials $A,B$ displayed above:
\[
2P\Bigl(v_0-\frac{v_1\,y}{2g}\Bigr)+E_0(A,B)+\sum_{j=1}^3c_j\,Q(\sigma_j)=0 .
\]
\item[(ii)] For the quintic weight $V_i^*(n)=n^3P_i(n)$, with $\ell=4$, $g=y-784$, the vector $c^*$ displayed above and the polynomials $A^*,B^*$ of Appendix~\ref{s:appendix}:
\[
2P\,g^4\,R_{V_i^*}(q)+E_4(A^*,B^*)+g^4\sum_{j=1}^3c_j^*\,Q(\sigma_j)=0 .
\]
\end{itemize}
\end{proposition}

\begin{proof}
These are identities between polynomials in $x,y$ with rational coefficients, verified by the program (Block~2). The divisibility $C_j\mid P-\kappa_jh_j^2$ is checked by division with remainder. In terms of $y$, the recursion \eqref{eq:Rj} reads $R_{j+1}=y\,\partial_yR_j-\frac{y}{2g}R_j$, because $q\,\dd/\dd q=y\,\dd/\dd y$ and $q/(2(1-q))=-y/(2g)$; in particular $R_{V_i}=v_0-v_1y/(2g)$. By Lemma~\ref{lem:euler}(a), $g^5R_{V_i^*}$ is a polynomial, and $g$ divides $P$, so both left-hand sides are polynomials. The program expands them and finds zero.
\end{proof}

\begin{remark}[Finding the primitives]\label{rem:primitives}
For given curves $\sigma_j$ and coefficients $c_j$, the identity \eqref{eq:cert} is a system of linear equations for the coefficients of $A$ and $B$. For the linear weights the system for $A,B$ of total degree at most $2$ (row IX1) or $1$ (row IX2) has the displayed pair as its only solution. For the quintic weights and $\ell=4$ the systems for degree at most $6$ (row IX1) and $5$ (row IX2) have $56$ and $42$ unknowns and rank $50$ and $39$; the solutions form affine spaces of dimension $6$ and $3$. The freedom is explained by the exact forms $\dd(FW/g^4)$: for a polynomial $F$ the pair
\[
A=P\,F_x+\tfrac12F\,P_x,\qquad B=P\,F_y+\tfrac12F\,P_y-\frac{4FP}{g}
\]
satisfies $E_4(A,B)=0$, and it has degree at most $\deg F+4$. The polynomials $F$ of degree at most $2$, respectively $1$, form spaces of dimension $6$ and $3$. The pairs of Appendix~\ref{s:appendix} are the solutions in which the coefficients of the non-pivot unknowns of a Gaussian elimination are zero.
\end{remark}

\subsection{The periods}\label{ss:periodsIX}
By Proposition~\ref{prop:period}, \eqref{eq:intIX} and Lemma~\ref{lem:beta}(b), every certificate \eqref{eq:cert} for a weight $V$ with $D=1$ and with the conics of the row gives $\frac{\ii\pi^2}{7}\SI_i[V]=4\pi\ii\sum_jc_j\,\I(\beta_{\sigma_j})$, that is,
\begin{equation}\label{eq:piIX}
\pi\,\SI_i[V]=28\sum_{j=1}^{3}c_j\,\I(\beta_{\sigma_j}),
\end{equation}
where the numbers $\I(\beta_{\sigma_j})$ depend on the row but not on the weight. The next proposition determines them.

\begin{proposition}[Periods for type IX]\label{prop:periodsIX}
With the conics of Section~\ref{ss:certIX},
\begin{align*}
\text{row IX1:}\quad&\I(\beta_{\sigma_1})=\I(\beta_{\sigma_2})=0,\qquad \I(\beta_{\sigma_3})=\frac52;\\
\text{row IX2:}\quad&\I(\beta_{\sigma_1})=0,\qquad \I(\beta_{\sigma_2})=\frac{1}{36\sqrt5},\qquad \I(\beta_{\sigma_3})=-\frac13 .
\end{align*}
\end{proposition}

The proof occupies the rest of this subsection. It uses the following bounds for $\pi$ and two enclosures of partial sums. Let $A_k(D)=\sum_{i=0}^{k}(-1)^i/\bigl((2i+1)D^{2i+1}\bigr)$. Machin's formula $\pi=16\arctan\frac15-4\arctan\frac1{239}$ and the alternating series for the arctangent give $16A_{17}(5)-4A_{16}(239)<\pi<16A_{16}(5)-4A_{17}(239)$, and these rational numbers satisfy
\begin{equation}\label{eq:pibounds}
3.1415926535897932<\pi<3.1415926535897933 .
\end{equation}

\begin{lemma}\label{lem:enclIX}
Let $S_N$ be the partial sum of \eqref{eq:SI} over $0\le n\le N$ with $V=V_i$, and $B_N$ as in \eqref{eq:tail}.
\begin{itemize}
\item[(a)] In the row IX1, $S_{15}=1715.6691\ldots$ and $B_{15}\bigl(\tfrac{25}{49};367,4290\bigr)=3.163\ldots$; hence $1710<\SI_1[V_1]<1720$.
\item[(b)] In the row IX2, $S_{220}=266.73759774809946\ldots$ and $B_{220}\bigl(\tfrac{40}{49};137,540\bigr)<2.3\cdot10^{-14}$; hence
\[
266.7375977480994<\SI_2[V_2]<266.7375977480996 .
\]
\end{itemize}
\end{lemma}

\begin{proof}
The partial sums and the tail bounds are rational numbers, computed exactly from \eqref{eq:T} and \eqref{eq:tail}; the program (Block~2) verifies the inequalities $1710<S_{15}-B_{15}$, $S_{15}+B_{15}<1720$ and the corresponding ones for $S_{220}\pm B_{220}$. By Lemma~\ref{lem:modelIX}(c), $|\SI_i[V_i]-S_N|\le B_N$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:periodsIX} for the row IX1]
The curves have rational coefficients and $\kappa_1=-\frac1{12}$, $\kappa_2=-1024$ are negative, so $\I(\beta_{\sigma_1})=\I(\beta_{\sigma_2})=0$ by Lemma~\ref{lem:symIX}. Since $\kappa_3=\frac4{25}$, the same lemma gives $\I(\beta_{\sigma_3})=\frac52\,n$ with $n\in\Z$. By Proposition~\ref{prop:certIX}(i) and \eqref{eq:piIX},
\[
\pi\,\SI_1[V_1]=28\cdot77\cdot\tfrac52\,n=5390\,n .
\]
By Lemma~\ref{lem:enclIX}(a) and \eqref{eq:pibounds}, $5369<\pi\,\SI_1[V_1]<5418$. Hence $n=1$.
\end{proof}

For the row IX2 all three $\kappa_j$ are positive and Lemma~\ref{lem:symIX} leaves three integers. They are bounded by Lemma~\ref{lem:degree} and separated by an arithmetic argument.

\begin{lemma}\label{lem:threeintegers}
In the row IX2 there are integers $n_1,n_2,n_3$ with $|n_j|\le64$ such that $\I(\beta_{\sigma_j})=n_j/\sqrt{\kappa_j}$, that is,
\[
\I(\beta_{\sigma_1})=\frac{16\sqrt2}{3}\,n_1,\qquad \I(\beta_{\sigma_2})=\frac{n_2}{36\sqrt5},\qquad \I(\beta_{\sigma_3})=\frac{n_3}{3},
\]
and
\begin{equation}\label{eq:threeintegers}
\frac{3\pi}{98}\,\SI_2[V_2]=2\sqrt2\,n_1+7\sqrt5\,n_2-10\,n_3 .
\end{equation}
\end{lemma}

\begin{proof}
The integers exist by Lemma~\ref{lem:symIX}, and $\kappa_1^{-1/2}=\sqrt{512/9}=\frac{16\sqrt2}3$, $\kappa_2^{-1/2}=6480^{-1/2}=\frac1{36\sqrt5}$, $\kappa_3^{-1/2}=\frac13$. As Laurent polynomials in $t,s$, the function $x$ has exponents in $[-1,1]\times\{0\}$ and $y=xz$ in $[-1,1]^2$; a polynomial of total degree two in $x,y$ therefore has exponents in $[-2,2]^2$. Lemma~\ref{lem:degree} with $k=k'=2$, applied to the functions $C_j$, $f=h_j/W$ of the proof of Lemma~\ref{lem:beta}(c), gives $|n_j|\le(2\cdot2+2\cdot2)^2=64$. Finally \eqref{eq:piIX} with $c=(\frac7{16},1470,-35)$ gives
\[
\pi\,\SI_2[V_2]=\frac{196\sqrt2}{3}\,n_1+\frac{686\sqrt5}{3}\,n_2-\frac{980}{3}\,n_3 ,
\]
and multiplication by $\frac3{98}$ gives \eqref{eq:threeintegers}.
\end{proof}

\begin{lemma}[Gap]\label{lem:gap}
Let $n_1,n_2,n_3$ be integers with $|n_j|\le64$ and
\[
\Delta=2\sqrt2\,n_1+7\sqrt5\,(n_2-1)-10\,(n_3+1).
\]
If $\Delta\ne0$, then $|\Delta|>2000^{-3}$. If $\Delta=0$, then $(n_1,n_2,n_3)=(0,1,-1)$.
\end{lemma}

\begin{proof}
The number $\Delta$ is an algebraic integer of the field $\Q(\sqrt2,\sqrt5)$, which is Galois over $\Q$ of degree four; its conjugates are the four numbers $\pm2\sqrt2\,n_1\pm7\sqrt5\,(n_2-1)-10\,(n_3+1)$. Since $\sqrt2<\frac32$ and $\sqrt5<\frac94$, each of them has absolute value at most
\[
2\cdot\tfrac32\cdot64+7\cdot\tfrac94\cdot65+10\cdot65=192+1023.75+650<2000 .
\]
If $\Delta\ne0$, the product of the four conjugates is a nonzero rational integer, hence of absolute value at least $1$, and $|\Delta|>2000^{-3}$. If $\Delta=0$, then $n_1=0$, $n_2=1$ and $n_3=-1$, because $1,\sqrt2,\sqrt5$ are linearly independent over $\Q$: a relation $\alpha+\beta\sqrt2+\gamma\sqrt5=0$ with rational coefficients gives $2\beta^2+5\gamma^2+2\beta\gamma\sqrt{10}=\alpha^2$, hence $\beta\gamma=0$, and then $\alpha=\beta=\gamma=0$ since $\sqrt2$, $\sqrt5$ and $\sqrt{10}$ are irrational.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:periodsIX} for the row IX2]
Let $n_1,n_2,n_3$ be the integers of Lemma~\ref{lem:threeintegers} and $\Delta$ as in Lemma~\ref{lem:gap}. By \eqref{eq:threeintegers},
\[
\Delta=\frac{3\pi}{98}\,\SI_2[V_2]-\bigl(10+7\sqrt5\bigr).
\]
Write $p^-<\pi<p^+$ for the bounds \eqref{eq:pibounds}, $s^-<\SI_2[V_2]<s^+$ for those of Lemma~\ref{lem:enclIX}(b), and $r^-<\sqrt5<r^+$ with $r^-=2.2360679774997896$, $r^+=2.2360679774997897$, which hold by squaring. Then
\[
-10^{-14}<\tfrac{3}{98}\,p^-s^--10-7\,r^+<\Delta<\tfrac{3}{98}\,p^+s^+-10-7\,r^-<2\cdot10^{-14};
\]
these are inequalities between rational numbers, verified by the program. Hence $|\Delta|<10^{-12}<2000^{-3}=1.25\cdot10^{-10}$, and Lemma~\ref{lem:gap} gives $\Delta=0$ and $(n_1,n_2,n_3)=(0,1,-1)$. The values of $\I(\beta_{\sigma_j})$ follow from Lemma~\ref{lem:threeintegers}.
\end{proof}

\subsection{Proof of Theorems~\ref{thm:B} and~\ref{thm:C}}\label{ss:proofBC}
The evaluation of a weighted sum now only requires a certificate. This is recorded in general form.

\begin{corollary}\label{cor:weights}
Let $i\in\{1,2\}$ and let $V$ be a polynomial for which a certificate \eqref{eq:cert} holds with $q=y/784$, $D=1$, some $\ell\ge0$ with $g=y-784$, the three conics $\sigma_1,\sigma_2,\sigma_3$ of the row $i$, some coefficients $c_1,c_2,c_3\in\C$ and some polynomials $A,B$. Then
\[
\pi\,\SI_1[V]=70\,c_3\quad\text{in the row IX1},\qquad
\pi\,\SI_2[V]=28\,\Bigl(\frac{c_2}{36\sqrt5}-\frac{c_3}{3}\Bigr)\quad\text{in the row IX2}.
\]
\end{corollary}

\begin{proof}
Insert the periods of Proposition~\ref{prop:periodsIX} into \eqref{eq:piIX}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
By Proposition~\ref{prop:certIX}(i) and Corollary~\ref{cor:weights}, $\pi\,\SI_1[V_1]=70\cdot77=5390$ and
\[
\pi\,\SI_2[V_2]=28\,\Bigl(\frac{1470}{36\sqrt5}+\frac{35}{3}\Bigr)=\frac{686\sqrt5}{3}+\frac{980}{3}=\frac{98\,(10+7\sqrt5)}{3}. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
By Proposition~\ref{prop:certIX}(ii) and Corollary~\ref{cor:weights},
\[
\pi\,\SI_1[V_1^*]=70\,c_3^*=-\frac{7\cdot10094625109546871431151537}{24}=-\frac{70662375766828100018060759}{24},
\]
which is \eqref{eq:IX1S}; the term $n=0$ of the series vanishes. In the row IX2,
\begin{align*}
\pi\,\SI_2[V_2^*]&=28\,\Bigl(\frac{c_2^*}{36\sqrt5}-\frac{c_3^*}{3}\Bigr)\\
&=-\frac{28\cdot232138237384133897425}{324\cdot180}\,\sqrt5-\frac{28\cdot7013649181248175382}{729}\\
&=-\frac{49}{2916}\,\bigl(6632521068118111355\,\sqrt5+16031198128567258016\bigr),
\end{align*}
since
\begin{gather*}
\frac{28\cdot232138237384133897425}{324\cdot180}=\frac{49\cdot6632521068118111355}{2916},\\
\frac{28\cdot7013649181248175382}{729}=\frac{49\cdot16031198128567258016}{2916}.
\end{gather*}
This is \eqref{eq:IX2S}.
\end{proof}

\section{Remarks}\label{s:remarks}
The remarks of this section put the results in context. They are not used in the proofs of Theorems~\ref{thm:A}--\ref{thm:C}.

\subsection{The integers, numerically}\label{ss:numint}
The periods $\I(\beta_\sigma)$ are integrals of smooth forms over a torus and can be computed directly. This gives an independent test of Propositions~\ref{prop:periodsX} and~\ref{prop:periodsIX}.

\begin{remark}\label{rem:numint}
By Lemma~\ref{lem:beta}(b) and the formulas \eqref{eq:OmegaX}, \eqref{eq:OmegaIX},
\[
\I(\beta_\sigma)=-\frac{1}{4\pi\ii}\int_\Gamma\frac{Q(\sigma)}{2P}\,\Omega
\]
is the integral of an explicit real-analytic function of $(\arg t,\arg s)$ over $[0,2\pi]^2$. The rectangle rule with $600^2$ to $900^2$ nodes, on the tori with $\epsilon=0.25$ (type~X) and $\epsilon=0.1$ (type~IX), returns the following values of $\I(\beta_\sigma)\sqrt\kappa$, where $\sqrt\kappa$ is the principal square root; the deviation from the nearest integer is below $10^{-6}$ in every case.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lccccc@{}}\toprule
Row & X1 & X2 & X3 & IX1 & IX2\\\midrule
$\bigl(\I(\beta_{\sigma_j})\sqrt{\kappa_j}\bigr)_j$ & $(0,\,1)$ & $(0,\,0,\,-2)$ & $(0,\,0,\,-1)$ & $(0,\,0,\,1)$ & $(0,\,1,\,-1)$\\\bottomrule
\end{tabular}
\end{center}
These are the values of Propositions~\ref{prop:periodsX} and~\ref{prop:periodsIX}. In the row X2 the integer is $-2$: the lattice of Proposition~\ref{prop:latticeX} has step $K_2/2$, and the sum is twice the generator.
\end{remark}

\subsection{Scope}\label{ss:scope}
The following remarks describe what the argument does and does not cover.

\begin{remark}[Other weights]\label{rem:weights}
Corollary~\ref{cor:weights} applies to every polynomial weight that admits a certificate with the three conics of its row. For fixed $\ell$ and fixed degrees of $A,B$, the existence of a certificate for a given $V$ is a question of linear algebra over $\Q$, and the weights that admit one form a vector space containing $V_i$ and $V_i^*$. This is the mechanism behind the companions predicted by \cite[Conjecture~1.1]{Sun21} in the two cases at hand. For the rows of type~X the same question of linear algebra can be posed with the conics of Section~\ref{s:X} and the periods of Proposition~\ref{prop:periodsX}; it is not pursued here.
\end{remark}

\begin{remark}[Congruences]\label{rem:cong}
The series of Theorems~\ref{thm:A} and~\ref{thm:B} were found by Sun together with conjectural congruences modulo $p^2$ for the truncated sums and with divisibility properties of the partial sums \cite[Conjectures~4.2 and 4.3]{Sun23}, \cite[Conjectures~2.2--2.4]{Sun26}. Those statements are not addressed here.
\end{remark}

\begin{remark}[The choice of the torus]\label{rem:torus}
The radius $\mathrm e^\epsilon$ is slightly larger than $1$ only in order to keep the factors $t-t^{-1}$ and $s-s^{-1}$ of $W$ away from zero. On the unit torus the form $\Omega$ is still smooth, but the function $W$ vanishes along four circles, and the forms $\beta_\sigma$ and $\eta$ are no longer defined by the formulas of Section~\ref{s:forms}. The integral $\int_\Gamma R_V\,\Omega$ does not depend on $\epsilon$, because every term of the series is a constant term.
\end{remark}

\section{Code and reproducibility}\label{s:code}
The computations referred to in the text are collected in a package archived on Zenodo, \doi{10.5281/zenodo.25640132}, together with the programs of the other papers of this series; the folder of the present paper is \texttt{03\_Types\_IX\_X}. Its main file is the program \texttt{verify\_mixed.py}; the data of Sections~\ref{ss:certX} and~\ref{ss:certIX} are stored in the module \texttt{mixed\_data.py}, from which the displayed formulas of those sections and of the appendix were typeset. The program requires Python~3 with SymPy and is started by \texttt{python3 verify\_mixed.py}; a run takes less than a minute and ends with the line \texttt{ALL CHECKS PASSED}. The option \texttt{-{}-numeric}, which needs mpmath and NumPy in addition, adds the numerical block. The blocks are the following.
\begin{center}\small
\begin{tabular}{@{}c p{128mm}@{}}\toprule
Block & Content\\\midrule
1 & Type X. For the three rows: the divisibility $C\mid P-\kappa h^2$ for every splitting curve, with a negative control; the certificate \eqref{eq:certX} of Proposition~\ref{prop:certX}; the squares of the lattice steps in Proposition~\ref{prop:latticeX}; the inequalities of Lemma~\ref{lem:enclX} and of the proof of Theorem~\ref{thm:A}.\\[2pt]
2 & Type IX. For the two rows: the divisibility for the six conics; the certificates of Proposition~\ref{prop:certIX}(i) with the displayed primitives; the linear systems of Remark~\ref{rem:primitives}, their ranks, and the kernel described there; the certificates of Proposition~\ref{prop:certIX}(ii) with the primitives of Appendix~\ref{s:appendix}, which are recomputed and compared with the file \texttt{quintic\_primitives.json}; the multipliers in Lemma~\ref{lem:threeintegers}; the bounds \eqref{eq:pibounds}; the inequalities of Lemma~\ref{lem:enclIX}, of Lemma~\ref{lem:gap} and of the proof of Proposition~\ref{prop:periodsIX}; the constants in the proofs of Theorems~\ref{thm:B} and~\ref{thm:C}.\\[2pt]
3 & With \texttt{-{}-numeric}: the seven series against the closed forms with more than $45$ digits, and the winding numbers of Remark~\ref{rem:numint}.\\\bottomrule
\end{tabular}
\end{center}
Blocks~1 and~2 use only rational arithmetic and arithmetic in $\Q(\jj)$, where $\jj$ is carried as an indeterminate subject to $\jj^2=l$. The package also contains, unchanged, the three shorter programs with which the certificates were first verified: \texttt{check\_X.py} and \texttt{check\_IX.py} test the same polynomial identities in a different arrangement, and \texttt{audit\_sums.py} encloses each of the seven differences between $\pi$ times the sum and the closed form in an interval that contains zero and lies in $(-10^{-50},10^{-50})$, using $1201$ terms of each series.

A successful run verifies finitely many identities between explicit polynomials and finitely many inequalities between rational numbers. The lemmas of Section~\ref{s:winding}, the calculus of Section~\ref{s:forms}, the constant-term representations, the symmetry arguments and the norm argument are proved in the text and do not depend on the programs. The numerical block is a safeguard against errors of transcription and is not part of any proof.

\section{Provenance statement}\label{s:provenance}
The following statement describes the contributions of the two authors, the use of AI systems and the checks that were carried out.

\smallskip\noindent\emph{Contributions.} V.M. found the conics, the certificates and the statements of the three theorems. The audit carried out by S.P.M. added the complete proofs of the two lemmas on closed surfaces and of the lattice statements, the determination of the integers, and the appendix with the primitives for the weights of degree five.

\smallskip\noindent\emph{Use of AI systems.} V.M. used ChatGPT and Codex (OpenAI) extensively for mathematical exploration, proof development, numerical verification, programming and revision. S.P.M. used Claude (Anthropic) for the independent audit of the arguments, for working out and writing the detailed proofs of the present version, for the verification programs and for the preparation of the manuscript.

\smallskip\noindent\emph{Verification.} All polynomial identities of the certificates were verified in exact arithmetic by the program \texttt{verify\_mixed.py}, written during the audit; the programs of the folder \texttt{original} are those with which V.M. first verified them. The integers were confirmed by rational enclosures of the sums, and every series was compared numerically with its closed form. The authors are responsible for the content.

\appendix
\section{The primitives for the quintic weights}\label{s:appendix}
This appendix lists the polynomials $A^*,B^*$ of Proposition~\ref{prop:certIX}(ii). They are written with a common denominator, and the monomials are ordered by decreasing powers of $x$ and then of $y$.

\subsection*{Row IX1}
With $\ell=4$ and the vector $c^*$ of Section~\ref{ss:certIX}, the certificate for the weight $V_1^*(n)=n^3P_1(n)$ holds with the following polynomials of degree six.
{\footnotesize
\begin{align*}
30720\,A^*={}&-503899523742773701574907060883950x^{2}y^{3}+589957793285651383200431055786237600x^{2}y^{2}\\
&-293969619818460726433652312653402483200x^{2}y\\
&+110675379229748309786676504436035062784000x^{2}\\
&+36407973896716212052903455741479xy^{4}-32300328701397973336060461546329052xy^{3}\\
&+7813300688177434151926211838221792064xy^{2}\\
&-1038265574721939098089167307908253537280xy\\
&-2178282013538103899161635047304064901529600x+1637342178394957697739120576y^{6}\\
&-8726026340736139917552799835904y^{5}+25885814065649073478076563789254132y^{4}\\
&-32242546228869965934221370443667950912y^{3}\\
&+22082673968537200006567247535141798233088y^{2}\\
&-8099780557311715343731456319755300114120704y\\
&+1250566788553077939102017738442002113150582784,\\[4pt]
30720\,B^*={}&755849285614160552362360591325925x^{3}y^{2}+302863036550377161155194471332981600x^{3}y\\
&+341284470148206868005179664339145708800x^{3}-75308114340991017514910501015683x^{2}y^{3}\\
&-99382570116617113739280355429485516x^{2}y^{2}\\
&-23265038773280471092612313962539593088x^{2}y\\
&-15122259315128278680019767147389892193280x^{2}-2227562911107987313193498745769xy^{4}\\
&+9094264490782396704592306095170708xy^{3}-5879860265958250162168246508515695936xy^{2}\\
&+4765890041665841843921102949610951994368xy\\
&-620194864739901801633952205156895103238144x-1637342178394957697739120576y^{6}\\
&+7851400975568195118813634885760y^{5}-15016449771696462869127545197333872y^{4}\\
&+14598406547673559833338881820452927936y^{3}\\
&-7561045267169561922939984640422841462784y^{2}\\
&+1907279343297550056524296678165097250078720y\\
&-174282728408382328137796649316982440134705152 .
\end{align*}}

\subsection*{Row IX2}
With $\ell=4$ and the vector $c^*$ of Section~\ref{ss:certIX}, the certificate for the weight $V_2^*(n)=n^3P_2(n)$ holds with the following polynomials of degree five.
{\footnotesize
\begin{align*}
2430\,A^*={}&1962545488145373017539072x^{2}y^{3}-2276182211048229764823545856x^{2}y^{2}\\
&+658312617612780234899027853312x^{2}y-62779680990561189448757173288960x^{2}\\
&+216416913367394874344504xy^{4}-258412858195978257491116320xy^{3}\\
&+83058984327768257693600572416xy^{2}-11582408207402046977721131835392xy\\
&+791813413292558235642705365434368x+6752857981905821713263y^{5}\\
&+28773738187898345245488920y^{4}-18391575550675460407526439040y^{3}\\
&-1623904021136627542194857576448y^{2}+165101326012399545125544610791424y\\
&-67541036227124135575434031529984000,\\[4pt]
2430\,B^*={}&-2943818232218059526308608x^{3}y^{2}-1233404954556301593818981376x^{3}y\\
&+297970060906752999542641016832x^{3}-430624359652308857684992x^{2}y^{3}\\
&-508915245480563893770274560x^{2}y^{2}+104512455618578262066827936256x^{2}y\\
&-17726617910723751441809927806976x^{2}+308100664148281711392xy^{4}\\
&+756293755840223983814656xy^{3}+4161039438883881037504957440xy^{2}\\
&-597508648579465212665458575360xy+87189577782095619905491945816064x\\
&-68414323256334585313y^{5}+268649896893670621039088y^{4}\\
&-284173538815356324417909248y^{3}+498020611402488752828662816768y^{2}\\
&-161998328775027066286657151664128y+25731178575932654081206525904814080 .
\end{align*}}

\end{document}